%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{sfblue}{HTML}{1F5AA6}
\definecolor{sfbluefill}{HTML}{DCEAF7}
\definecolor{examber}{HTML}{B8560C}
\definecolor{examberfill}{HTML}{FDECE0}
\definecolor{locred}{HTML}{A62626}
\definecolor{locredfill}{HTML}{F8E4E2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Strict Separation of Superfluid Stiffness and Macroscopic Exchange Cycles\\[0.14em]
  at Fixed Temperature in the Three-Dimensional Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Strict Separation of Superfluid Stiffness and Macroscopic Exchange Cycles at Fixed Temperature in the Three-Dimensional Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 30, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Fixed-temperature separation of superfluid stiffness and macroscopic permutation cycles, Poisson-Dirichlet cycle statistics, and isotropic counterflow winding in the three-dimensional Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{bhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{bhrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.5mm}%
    \setlength{\rightmargin}{6.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.01}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.28\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PD}{\mathrm{PD}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}
\newcommand{\cS}{\mathcal S}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{separation}
\input{cycles}
\input{winding}
\input{discussion}
\appendix
\input{verification}
\clearpage

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{11.5pt}{15.4pt}\selectfont\papertitle\par}
  \vspace{0.40\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.10\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.10\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In Feynman's path-integral picture of bosonic matter, equilibrium superfluidity is intimately linked to macroscopic permutation cycles, and in the homogeneous three-dimensional ideal Bose gas both share the Bose--Einstein condensation threshold. When on-site repulsion is increased at fixed low positive temperature in the standard three-dimensional Bose--Hubbard model, do superfluidity and macroscopic exchange cycles disappear together, or does a distinct intermediate phase open between them? Here we prove unconditionally in the single-orbital soft-core model at canonical unit filling (\(N = L^3\) on periodic simple cubic tori of arbitrary integer side \(L \ge 3\), with no local occupation cutoff) that sweeping only the dimensionless repulsion \(g = U/t \ge 0\) at fixed hopping \(t > 0\) and any sufficiently large dimensionless inverse temperature \(v = \beta t\) separates the two phenomena by a margin that grows without bound upon cooling. Physically, strong repulsion penalizes local occupation fluctuations and extinguishes thermodynamic stiffness above a temperature-independent coupling, while virtual two-hop exchange on the scale \(2t^2/U\) sustains macroscopic cycles even at couplings proportional to \(v\). Along every sufficiently cold isotherm and every coordinate axis, the supremum of couplings with positive upper limiting helicity modulus stays bounded between temperature-independent positive constants, whereas the suprema for positive limiting two-particle same-cycle probability (ordinary limit or \(\liminf\) in \(L\)) and positive iterated infinite-cycle mass (ordinary limit or \(\limsup\) in \(L\)) stay bounded between temperature-independent positive multiples of \(v\); every exchange-to-stiffness endpoint ratio diverges upon cooling, and the upper limiting stiffness, lower limiting pair probability, and upper infinite-cycle mass each fail to be real-analytic at the supremum of its own positive set. Between weak-coupling superfluidity (at \(g = 0\) and on an explicit interacting window) and a high-repulsion localized regime where expected cycle-length tails decay exponentially in the cutoff and winding second moments decay exponentially in \(L\), an intermediate interval \(G \le g \le a v\) (for fixed \(G, a > 0\)) opens, occupying an asymptotically full fraction of \([0, a v]\) as \(v \to \infty\). Throughout this charge-localized interval, equilibrium stiffness decays exponentially in \(L\) and one-body correlations decay exponentially in distance; yet the expected fraction of particles in cycles longer than \(k\) converges to \(\theta \in [31/32, 1)\) as \(L \to \infty\) followed by \(k \to \infty\), two distinct uniformly sampled particles share a cycle with limiting probability \(\theta^2/2\), and the ranked cycle lengths normalized by \(L^3\) converge in distribution in every \(\ell^p\) (\(1 < p < \infty\)) to \(\theta X\), where \(X\) follows the Poisson--Dirichlet law of parameter one. Remarkably, these macroscopic cycles do not merely tangle locally: at each fixed \((v, g)\) in this interval, the expected sum of squared cycle windings divided by \(L\) converges along all integers \(L \to \infty\) to a common finite \(\kappa > 0\) in all three coordinate directions, and restricting the sum to cycles of length at least \(\rho L^3\) yields the limiting profile \(\kappa\max(1 - \rho/\theta, 0)^2\) uniformly for \(\rho \in [0, 1]\). Yet for all sufficiently large \(L\), the net cross-winding term between distinct cycles is negative and cancels this linear growth to exponential precision, leaving an exponentially small net winding second moment, while equilibrium histories with coexisting opposite-sign winding cycles carry all but an exponentially small remainder of the expected squared cycle winding, realizing a single-species equilibrium analogue of counterflow. All proofs of our theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In Feynman's path-integral representation of a quantum Bose gas~\cite{Feynman1953}, the canonical partition function at inverse temperature \(\beta > 0\) sums over closed imaginary-time particle worldlines joined across the temporal boundary \(\tau = \beta\) by a permutation \(\pi \in S_N\); Ginibre~\cite{Ginibre1965} developed a rigorous functional-integral treatment of interacting quantum gases in which permutation cycles organize the contributions of closed trajectories. Two global diagnostics extract macroscopic quantum coherence from this representation. First, under a uniform Peierls twist of total angle \(\varphi\) along coordinate axis \(i \in \{1,2,3\}\), the Pollock--Ceperley formula~\cite{Pollock1987,Ceperley1995} identifies the equilibrium superfluid stiffness (helicity modulus~\cite{Fisher1973,Rousseau2014}) with the second moment (which equals the variance by spatial reflection symmetry, since \(\E[W_i] = 0\)) of the total integer torus winding number \(W_i\):
\begin{equation}\label{eq:intro-pc}
  Y_L(v,g,i) := \frac{\Upsilon_{i,L}}{t} = \frac{L^2}{L^3}\,F_{i,L}''(0) = \frac{\E[W_i^2]}{v L},
\end{equation}
where \(t > 0\) is the nearest-neighbor hopping amplitude, \(v = \beta t > 0\) is the dimensionless inverse temperature, \(g = U/t \ge 0\) is the dimensionless on-site repulsion, and \(F_{i,L}(\varphi) = -v^{-1}\log \operatorname{Re} Z_L^{(i)}(\varphi)\) is the dimensionless twisted free energy built from the canonical trace \(Z_L^{(i)}(\varphi) = \Tr_{\mathrm{sym}}\,\ee^{-v H_L^{(i)}(\varphi)}\) projected onto the completely symmetric \(N\)-boson subspace. Second, the cycle decomposition of \(\pi\) records whether identical bosons form macroscopic permutation cycles: writing \(P_{2,L}\) for the probability that two distinct uniformly sampled particle labels share a cycle and \(T_{k,L}\) for the expected fraction of particles in cycles of length strictly greater than \(k\), the iterated limit \(\theta = \lim_{k\to\infty}\lim_{L\to\infty} T_{k,L}\) measures the infinite-cycle mass.

In the ideal Bose gas (\(g = 0\)), S\"ut\H{o}~\cite{Suto1993,Suto2002} proved that the infinite-cycle fraction equals the Bose--Einstein condensate fraction; moreover, because the signed windings of distinct cycles are statistically uncorrelated (\(J_L = 0\))~\cite{Pollock1987,Holzmann1999} and the single-cycle heat kernel yields \(Y_L \to 2\theta_0\) in our lattice normalization at sufficiently low temperature (Theorem~\ref{thm:ideal}), superfluid stiffness and macroscopic cycles remain tightly coupled. How cycles relate to condensation in interacting systems depends delicately on the range of the hopping and the interaction: for infinite-range hopping with hard cores, Boland and Pul\'e~\cite{Boland2008} proved that long cycles and condensation appear together (though with generally different densities), and for finite on-site repulsion with infinite-range hopping Boland~\cite{Boland2009} showed that the long-cycle density vanishes in the absence of condensation.

In this paper we study the standard three-dimensional single-orbital soft-core Bose--Hubbard model~\cite{Fisher1989,Jaksch1998} with nearest-neighbor hopping on the periodic simple cubic torus \(\Lambda_L = (\Z/L\Z)^3\) (\(L \ge 3\)) at canonical unit filling \(N = V = L^3\) and with no local occupation cutoff:
\begin{equation}\label{eq:intro-Hphys}
  H_{\mathrm{phys}}
  = -t \sum_{x\in\Lambda_L}\sum_{i=1}^{3}\bigl(b_{x+e_i}^\dagger b_x + b_x^\dagger b_{x+e_i}\bigr)
    + \frac{U}{2}\sum_{x\in\Lambda_L} n_x(n_x - 1),
  \qquad t > 0,\; U \ge 0.
\end{equation}
Quantum Monte Carlo simulations locate the zero-temperature unit-filling superfluid--Mott transition at \(U_c/t \approx 29.34\)~\cite{Capogrosso2007}, the transition has been realized experimentally in three-dimensional optical lattices~\cite{Greiner2002}, and strong-coupling expansions describe the Mott boundary~\cite{Freericks1996}. On the rigorous side, Aizenman et al.~\cite{Aizenman2004} used reflection positivity in a half-filled hard-core lattice boson model to prove low-temperature condensation at weak staggered potential and a Mott gap at strong staggered potential, while Fern\'andez, Fr\"ohlich and Ueltschi~\cite{Fernandez2006} applied cluster expansions to establish a unit-density Mott regime under a local occupancy cap of two; here we prove exponential one-body and stiffness decay without any occupation cutoff above a temperature-independent repulsion threshold \(g \ge 10^{19}\).

Once short-range repulsion suppresses local density fluctuations at unit filling, charge transport and particle-label exchange decouple onto parametrically distinct energy scales. Although creating a real doublon--holon pair costs bare energy \(U\), two neighboring bosons can still swap labels via a transient virtual doublon--holon excursion in either hopping order, producing a leading bosonic superexchange scale \(2t^2/U\) (the single-species counterpart of virtual spin exchange in optical lattices~\cite{Kuklov2003,Duan2003,Trotzky2008}) and dimensionless exchange time \(s = 2\beta t^2/U = 2v/g\). Building on Ueltschi's crystal argument~\cite{Ueltschi2006,UeltschiCycles2006} and random-loop representations~\cite{Toth1993,Ueltschi2013,Barp2015}, this separation of scales predicts that along a single cold isotherm (fixing \(v = \beta t\) and increasing only \(g = U/t\)), equilibrium stiffness vanishes at a temperature-independent coupling \(g = O(1)\), whereas macroscopic permutation cycles persist up to \(g = \Theta(v)\) before finally localizing into finite cycles when \(2v/g\) drops below an \(O(1)\) scale.

\subsection{Main results along a fixed-temperature sweep}\label{subsec:intro-results}

The goal of this paper is to prove this fixed-temperature separation unconditionally directly from the microscopic canonical Hamiltonian~\eqref{eq:intro-Hphys}, and to determine both the full cycle-length distribution and the exact thermodynamic limits of individual-cycle and cross-cycle winding throughout the intermediate normal exchange-cycle phase. Every thermodynamic limit in this paper first fixes \((v, g)\) and sends the side length \(L \to \infty\) through \emph{all} integers \(L \ge 3\) (with no parity restriction and no box-dependent coupling); in the iterated infinite-cycle fractions \(\theta_+(v,g) := \inf_{k\in\Nat}\limsup_{L\to\infty} T_{k,L}\) and \(\theta_-(v,g) := \inf_{k\in\Nat}\liminf_{L\to\infty} T_{k,L}\), the length cutoff \(k \to \infty\) is taken only after \(L \to \infty\).

For fixed \(v > 0\) and coordinate axis \(i \in \{1,2,3\}\), let \(Y_+(v,g,i) := \limsup_{L\to\infty} Y_L(v,g,i)\) and \(P_-(v,g) := \liminf_{L\to\infty} P_{2,L}(v,g)\), and define both the extremal positive sets and their ordinary-limit restrictions:
\begin{equation}\label{eq:intro-sets}
\begin{alignedat}{2}
  \cS_v^{(i)} &:= \{g \ge 0 : Y_+(v,g,i) > 0\}, &\qquad
  \cS_v^{(i,\mathrm{ord})} &:= \{g \ge 0 : \exists\, a > 0,\; \lim_{L\to\infty} Y_L = a\}, \\
  \cM_v &:= \{g \ge 0 : P_-(v,g) > 0\}, &\qquad
  \cM_v^{\mathrm{ord}} &:= \{g \ge 0 : \exists\, a > 0,\; \lim_{L\to\infty} P_{2,L} = a\}, \\
  \cI_v &:= \{g \ge 0 : \theta_+(v,g) > 0\}, &\qquad
  \cI_v^{\mathrm{ord}} &:= \bigl\{g \ge 0 : \exists\, a > 0,\; \exists\, f : \Nat \to \R, \\
  &&&\qquad\; (\forall k,\, \lim_{L\to\infty} T_{k,L} = f(k)) \land \lim_{k\to\infty} f(k) = a\bigr\}.
\end{alignedat}
\end{equation}
Denote their suprema by \(u_Y^{\mathrm{ord}} := \sup \cS_v^{(i,\mathrm{ord})}\), \(u_Y^+ := \sup \cS_v^{(i)}\), \(u_P^{\mathrm{ord}} := \sup \cM_v^{\mathrm{ord}}\), \(u_P^- := \sup \cM_v\), \(u_\theta^{\mathrm{ord}} := \sup \cI_v^{\mathrm{ord}}\), and \(u_\theta^+ := \sup \cI_v\). Writing
\begin{equation}\label{eq:intro-IJ}
  I_L := \E\biggl[\sum_{\cC} W_{\cC,i}^2\biggr],
  \qquad
  J_L := \E\biggl[\sum_{\cC}\sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}\biggr],
  \qquad
  I_L + J_L = \E[W_i^2] = v L\,Y_L,
\end{equation}
our main results establish four structural pillars along a single fixed-temperature sweep (illustrated in Figure~\ref{fig:overview}):

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.05,0.95) rectangle (8.55,5.65);

  \fill[sfbluefill] (1.62,0.95) rectangle (2.82,5.65);

  \fill[examberfill] (4.10,0.95) rectangle (6.22,5.65);

  \fill[locredfill] (7.34,0.95) rectangle (8.55,5.65);

  \draw[sfblue,line width=0.8pt] (1.62,0.95) -- (1.62,5.65);
  \draw[sfblue,line width=0.8pt] (2.82,0.95) -- (2.82,5.65);
  \draw[examber,line width=0.85pt] (4.10,0.95) -- (4.10,5.65);
  \draw[examber,line width=0.85pt] (6.22,0.95) -- (6.22,5.65);
  \draw[locred,line width=0.85pt] (7.34,0.95) -- (7.34,5.65);

  \draw[midgray,densely dotted,line width=0.7pt] (3.88,0.95) -- (3.88,3.40);

  \fill[sfblue!28] (1.62,4.090) rectangle (2.82,4.850);
  \draw[sfblue,line width=1.1pt] (1.62,4.090) -- (2.82,4.090);
  \draw[sfblue,densely dashed,line width=0.8pt] (1.62,4.850) -- (2.82,4.850);

  \fill[examber!38] (4.10,2.839) rectangle (6.22,2.900);
  \draw[examber,line width=1.2pt] (4.10,2.839) -- (6.22,2.839);
  \draw[examber,densely dotted,line width=0.75pt] (4.10,2.900) -- (6.22,2.900);

  \fill[locred!38] (4.10,1.865) rectangle (6.22,1.925);
  \draw[locred,dash dot,line width=1.15pt] (4.10,1.865) -- (6.22,1.865);
  \draw[locred,densely dotted,line width=0.75pt] (4.10,1.925) -- (6.22,1.925);

  \draw[sfblue,line width=1.5pt] (3.88,0.97) -- (8.55,0.97);
  \draw[examber,densely dashed,line width=1.15pt] (7.34,0.97) -- (8.55,0.97);

  \draw[sfblue,line width=0.8pt] (2.84,2.38) -- (3.86,2.38);
  \draw[sfblue,line width=0.8pt] (2.84,2.30) -- (2.84,2.46);
  \draw[sfblue,line width=0.8pt] (3.86,2.30) -- (3.86,2.46);
  \node[anchor=south,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=sfblue,inner sep=1.5pt]
    at (3.35,2.44) {\(u_Y^+\)};

  \draw[examber,line width=0.8pt] (6.24,2.38) -- (7.32,2.38);
  \draw[examber,line width=0.8pt] (6.24,2.30) -- (6.24,2.46);
  \draw[examber,line width=0.8pt] (7.32,2.30) -- (7.32,2.46);
  \node[anchor=south,font=\fontsize{5.7pt}{6.6pt}\selectfont,text=examber,inner sep=1.5pt]
    at (6.78,2.44) {\(u_P^{\mathrm{ord}}, u_\theta^+\)};

  \draw[black,<->,line width=0.8pt] (3.92,1.38) -- (6.18,1.38);
  \node[anchor=south,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=1.5pt]
    at (5.08,1.42) {\(u_Y^+ < u_P^{\mathrm{ord}}\)};

  \node[anchor=north,font=\fontsize{5.1pt}{6.0pt}\selectfont\bfseries,text=sfblue,align=center]
    at (2.22,5.50) {Superfluid\\[-0.5pt]\(Y_+ \ge 1.61\)};
  \node[anchor=north,font=\fontsize{5.5pt}{6.5pt}\selectfont\bfseries,text=examber,align=center]
    at (5.16,5.52) {Normal\\[-0.5pt]exchange\\[-0.5pt]\(Y_+ = 0,\; \theta_+ \ge \tfrac{31}{32}\)\\[-0.5pt]\(P_- = \theta^2/2\)};
  \node[anchor=north,font=\fontsize{5.2pt}{6.1pt}\selectfont\bfseries,text=locred,align=center]
    at (7.945,5.50) {Localized\\[-0.5pt]\(Y_+ = 0\)\\[-0.5pt]\(\theta_+ = 0\)};

  \fill[sfblue!28] (2.94,4.68) rectangle (3.26,4.82);
  \draw[sfblue,line width=1.1pt] (2.94,4.68) -- (3.26,4.68);
  \node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont,inner sep=0pt] at (3.34,4.75) {\(Y_+\)};
  \draw[examber,line width=1.2pt] (2.94,4.35) -- (3.26,4.35);
  \node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont,inner sep=0pt] at (3.34,4.35) {\(\theta_+\)};
  \draw[locred,dash dot,line width=1.15pt] (2.94,3.98) -- (3.26,3.98);
  \node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont,inner sep=0pt] at (3.34,3.98) {\(P_-\)};

  \node[anchor=north west,font=\scriptsize\bfseries,inner sep=0pt] at (1.12,5.56) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.05,0.95) rectangle (8.55,5.65);
\fill[sfblue] (1.05,4.79) circle (1.9pt);
\draw[examber,fill=white,line width=0.9pt] (1.05,2.87) circle (1.9pt);
\fill[locred] (1.05,1.895) circle (1.7pt);

\foreach \tx in {1.05, 1.62, 2.82, 3.88, 4.10, 6.22, 7.34, 8.55} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.65) -- (\tx,5.53);
}
\foreach \tx in {2.22, 5.16, 7.945} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.65) -- (\tx,5.58);
}
\foreach \ty in {0.95, 1.925, 2.90, 4.85} {
  \draw[black,line width=0.55pt] (1.05,\ty) -- (1.17,\ty);
  \draw[black,line width=0.55pt] (8.55,\ty) -- (8.43,\ty);
}
\draw[black,line width=0.4pt] (1.05,3.875) -- (1.13,3.875);
\draw[black,line width=0.4pt] (8.55,3.875) -- (8.47,3.875);

\node[below=2pt,font=\scriptsize] at (1.05,0.95) {\(0\)};
\node[below=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=sfblue] at (1.70,0.95) {\(\frac{2^{18}}{v}\)};
\node[below=2pt,font=\scriptsize,text=sfblue] at (2.82,0.95) {\(2^{-26}\)};
\node[below=2pt,font=\fontsize{5.7pt}{6.5pt}\selectfont,text=midgray] at (3.72,0.95) {\(10^{19}\)};
\node[below=2pt,font=\scriptsize,text=examber] at (4.16,0.95) {\(G\)};
\node[below=2pt,font=\scriptsize,text=examber] at (6.22,0.95) {\(\frac{2v}{\sigma}\)};
\node[below=2pt,font=\scriptsize,text=locred] at (7.38,0.95) {\(\frac{2v}{\log(9/7)}\)};
\node[font=\footnotesize] at (4.80,0.08) {Dimensionless repulsion \(g = U/t\) (schematic scale)};

\node[left=2pt,font=\scriptsize] at (1.05,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.05,1.925) {\(\frac{1}{2}\)};
\node[left=2pt,font=\scriptsize] at (1.05,2.90) {\(1\)};
\node[left=2pt,font=\scriptsize] at (1.05,4.85) {\(2\)};
\node[rotate=90,font=\footnotesize] at (0.34,3.30) {Thermodynamic observables};

\begin{scope}
  \clip (9.75,0.95) rectangle (15.15,5.65);

  \fill[sfbluefill]
    (10.38,5.65) -- (10.92,5.65) -- (10.92,2.25) -- (10.56,2.25)
    .. controls (10.47,3.35) and (10.41,4.50) .. (10.38,5.65) -- cycle;
  \draw[sfblue,line width=0.8pt] (10.92,2.25) -- (10.92,5.65);
  \draw[sfblue,line width=0.8pt] (10.56,2.25) .. controls (10.47,3.35) and (10.41,4.50) .. (10.38,5.65);

  \fill[examberfill]
    (11.62,2.25) -- (12.22,2.25) -- (13.88,5.65) -- (11.62,5.65) -- cycle;
  \draw[examber,line width=0.9pt] (11.62,2.25) -- (11.62,5.65);
  \draw[examber,line width=0.9pt] (12.22,2.25) -- (13.88,5.65);
  \draw[examber,line width=0.8pt] (11.62,2.25) -- (12.22,2.25);

  \fill[locredfill]
    (12.66,2.25) -- (15.15,2.25) -- (15.15,5.65) -- (14.62,5.65) -- cycle;
  \draw[locred,line width=0.9pt] (12.66,2.25) -- (14.62,5.65);
  \draw[locred,line width=0.8pt] (12.66,2.25) -- (15.15,2.25);

  \draw[midgray,densely dashed,line width=0.75pt] (11.38,1.25) -- (11.38,5.65);

  \draw[black,line width=1.05pt,->] (9.75,3.40) -- (15.05,3.40);
  \fill[sfblue] (10.68,3.40) circle (1.7pt);
  \fill[examber] (12.15,3.40) circle (1.7pt);
  \fill[locred] (14.15,3.40) circle (1.7pt);

  \node[anchor=north west,font=\scriptsize\bfseries,inner sep=0pt] at (9.83,5.56) {(b)};
  \node[anchor=center,font=\fontsize{6.0pt}{7.0pt}\selectfont\bfseries,text=sfblue]
    at (10.66,4.78) {SF};
  \node[anchor=center,font=\fontsize{6.1pt}{7.2pt}\selectfont\bfseries,text=examber,align=center]
    at (12.38,4.96) {Normal\\[-0.5pt]exchange};
  \node[anchor=center,font=\fontsize{6.1pt}{7.2pt}\selectfont\bfseries,text=locred,align=center]
    at (14.34,2.78) {Localized\\[-0.5pt]cycles};
  \node[anchor=south east,font=\fontsize{5.6pt}{6.4pt}\selectfont,inner sep=1pt]
    at (15.04,3.45) {Fixed-\(v\) sweep};
  \node[anchor=south,font=\fontsize{5.6pt}{6.4pt}\selectfont,text=examber,rotate=64.0,inner sep=1.5pt]
    at (13.17,4.36) {\(g = 2v/\sigma\)};
  \node[anchor=north,font=\fontsize{5.5pt}{6.3pt}\selectfont,text=locred,rotate=60.0,inner sep=1.5pt]
    at (14.16,4.54) {\(g = 2v/\log(9/7)\)};
  \node[anchor=east,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=midgray]
    at (11.32,1.46) {\(g = 10^{19}\)};
\end{scope}

\draw[black,line width=0.7pt] (9.75,0.95) rectangle (15.15,5.65);
\foreach \tx in {9.75, 11.62, 13.38, 15.15} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.65) -- (\tx,5.53);
}
\foreach \ty in {0.95, 2.25, 3.40, 5.65} {
  \draw[black,line width=0.55pt] (9.75,\ty) -- (9.87,\ty);
  \draw[black,line width=0.55pt] (15.15,\ty) -- (15.03,\ty);
}
\node[below=2pt,font=\scriptsize] at (9.75,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=examber] at (11.62,0.95) {\(G\)};
\node[font=\footnotesize] at (12.45,0.08) {Repulsion \(g = U/t\)};

\node[left=2pt,font=\scriptsize] at (9.75,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (9.75,2.25) {\(v_0\)};
\node[left=2pt,font=\scriptsize] at (9.75,3.40) {\(v\)};
\node[rotate=90,font=\footnotesize] at (9.08,3.30) {Inverse temperature \(v = \beta t\)};
\end{tikzpicture}
\caption{Certified fixed-temperature phase structure of the three-dimensional unit-filling Bose--Hubbard model~\eqref{eq:intro-Hphys}.
\textbf{(a)} Certified horizontal bounds on the thermodynamic observables along the dimensionless repulsion \(g = U/t \ge 0\) (schematic horizontal scale; linear vertical scale) at a single fixed inverse temperature \(v = \beta t \ge v_0 \ge 2^{45}\) (Theorem~\ref{thm:ordinary-sep}). Three certified regimes are shaded, while unproved transition regions remain pure white: weak-coupling superfluidity on \([2^{18}/v, 2^{-26}]\) (blue, where \(Y_+ \in [1.61, 2]\), plus illustrative markers at the ideal endpoint \(g = 0\) indicating the coarse certified bounds \(Y_L \to 2\theta_0 \in [31/16, 2)\), \(\theta_+ = \theta_0 \in [31/32, 1)\), and \(P_- = \theta_0^2/2 \in [961/2048, 1/2)\)), the intermediate normal exchange-cycle interval \([G, 2v/\sigma]\) (amber, where \(Y_+ = 0\) on the shared zero baseline yet \(\theta_+ \in [31/32, 1)\) and \(P_- = \theta^2/2 \in [961/2048, 1/2)\)), and the high-repulsion localized regime \(g \ge 2v/\log(9/7)\) (red, where \(Y_+ = \theta_+ = P_- = 0\) on the shared zero baseline and cycle tails decay exponentially; at finite \(L > 0\), \(Y_L\) remains strictly positive). Horizontal brackets mark the certified endpoint enclosures \(2^{-26} \le u_Y^+ \le 10^{19} \le G < 2v/\sigma \le u_P^{\mathrm{ord}} \le u_P^- \le u_\theta^{\mathrm{ord}} = u_\theta^+ \le 2v/\log(9/7)\) (with \(10^{19}\) indicated by the vertical dotted line), and \(Y_+\), \(P_-\), and \(\theta_+\) each fail to be real-analytic at the supremum of their own positive set (Theorem~\ref{thm:nonanalytic}); no monotonicity inside the certified bands is assumed.
\textbf{(b)} Two-parameter \((g, v)\) map (schematic scale) showing how a single horizontal fixed-\(v\) sweep traverses all three certified regimes, why the amber exchange trapezoid already has positive base width \(2v_0/\sigma - G \ge G\) at \(v = v_0\) and approaches relative measure \(1\) inside \([0, 2v/\sigma]\) as \(v \to \infty\), and why the endpoint ratio \(u_P^-/u_Y^+\) diverges upon cooling.}
\label{fig:overview}
\end{figure}

\begin{enumerate}
  \item \emph{Strict fixed-temperature endpoint separation and nonanalyticity (Section~\ref{sec:separation}).}
  There exist temperature-independent constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(v_0 \ge 2^{45}\) such that for every fixed \(v \ge v_0\) and every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:intro-chain}
    0 \le u_Y^{\mathrm{ord}} \le u_Y^+ \le 10^{19} \le G < \frac{2v}{\sigma}
    \le u_P^{\mathrm{ord}} \le u_P^- \le u_\theta^{\mathrm{ord}} = u_\theta^+
    \le \frac{2v}{\log(9/7)}.
  \end{equation}
  In particular, \(u_Y^+ < u_P^{\mathrm{ord}}\) (and \(t\,u_Y^+ < t\,u_P^{\mathrm{ord}}\) in physical energy units for every \(t > 0\)), the ratio \(u_P^-/u_Y^+\) diverges to \(+\infty\) as \(v \to \infty\), and each of \(g \mapsto Y_+(v,g,i)\), \(g \mapsto P_-(v,g)\), and \(g \mapsto \theta_+(v,g)\) fails to be real-analytic at the supremum of its own positive set. Along the same isotherm, \(Y_L \to 2\theta \ge 31/16\) at the ideal endpoint \(g = 0\), \(\liminf_L Y_L \ge 161/100\) on the sliding weak-coupling interval \(2^{18}/v \le g \le 2^{-26}\), \(Y_L \to 0\) with exponential one-body decay for all \(g \ge 10^{19}\) (at every \(v \ge 1\)), and for \(g \ge 2v/\log(9/7)\) both \(Y_L \to 0\) and \(\theta_\pm = 0\) with uniform exponential cycle-length tails \(T_{k,L} \le B\ee^{-bk}\) (\(L \ge 3\)), \(P_{2,L} = O(1/V)\), and exponential decay of \(I_L + \E[W_i^2]\) (\(L \ge 19\)). Moreover, the Borel normal exchange phase fills \([0, 2v/\sigma]\) with relative Lebesgue measure tending to \(1\) as \(v \to \infty\), and for any tolerance \(\eta > 0\), raising \((G, \sigma)\) drives \(\theta \ge 1 - \eta\) and \(P_- \ge 1/2 - \eta\).

  \item \emph{Cycle-length thermodynamics and the \(\theta\,\PD(1)\) law (Section~\ref{sec:cycles}).}
  For every \(v \ge 1\) and \(g \ge 10^{19}\), every fixed cutoff \(k\) admits an ordinary limit \(f(k) = \lim_{L\to\infty} T_{k,L}\) with \(f(k) \to \theta = \theta_- = \theta_+\) and vanishing variance of the finite-cutoff cycle fraction. Throughout the temperature-independent strong-exchange wedge \(g \ge G\), \(2v/g \ge \sigma\), we have \(\theta \in [31/32, 1)\) (strictly below \(1\) because singleton cycles retain positive mass at all finite parameters), \(P_{2,L} \to \theta^2/2 \ge 961/2048\), moving-cutoff fractions above any \(k_L \to \infty\) with \(k_L/V \to 0\) converge to \(\theta\) in \(L^p\) for every \(p > 0\), the tail profile obeys \(T_{k,L} = \max(\theta - k/V, 0) + o(1)\) uniformly for \(k, L \ge M\), the expected number of cycles in \((aV, bV]\) converges to \(\log(b/a)\) for \(0 < a \le b \le \theta\), each injective all-long \(r\)-label successor event occurs with limiting probability \(\theta^r/r!\), and the ranked normalized cycle lengths converge weakly in \(\ell^p\) for every \(1 < p < \infty\) to \(\theta\,\PD(1)\) (the Poisson--Dirichlet law of parameter \(1\)~\cite{Kingman1975} scaled by \(\theta\)).

  \item \emph{Exact isotropic winding limits and counterflow cancellation (Section~\ref{sec:winding}).}
  Throughout the strong-exchange wedge \(g \ge G\), \(2v/g \ge \sigma\), aggregate per-cycle squared winding grows linearly with \(L\) while inter-cycle counterflow cancels the net winding to exponential precision. Combining multi-strip trial-current lower bounds, finite-volume quadratic and Golden--Thompson Laplace current estimates, polylogarithmic growth bounds establishing exact exponents \(1\) for \(I_L, -J_L\) and \(2\) for \(I_{2,L} = \E[(\sum_{\cC} W_{\cC,i}^2)^2]\), triple-averaged dyadic flux duality removing the logarithmic factor to give \(I_L/L \le A_1(v,g)\), and a direct finite-box Cauchy comparison of truncated conditional adjoint gradients (avoiding any unproved infinite-volume corrector), we prove that at every fixed \((v,g)\) in the wedge there exists a finite isotropic coefficient \(\kappa \ge c(2v/g) > 0\) such that along all integers \(L \to \infty\) and all three axes \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:intro-kappa}
    \frac{I_L}{L} \to \kappa,
    \qquad
    \frac{J_L}{L} \to -\kappa,
    \qquad
    \frac{I_L - J_L}{v L} \to \frac{2\kappa}{v} \ge \frac{4c}{g},
    \qquad
    0 \le I_L + J_L \le A\ee^{-L},
  \end{equation}
  where the final bound holds for all sufficiently large \(L\) at fixed \((v,g)\) with universal \(A > 0\). Moreover, squared winding is localized on macroscopic cycles: for every continuous \(\varphi : \R \to \R\), \(L^{-1}\E[\sum_{\cC} W_{\cC,i}^2 \varphi(\abs{\cC}/V)] \to 2\kappa\int_0^1 (1-x)\varphi(\theta x)\,\dd x\), and the normalized expected squared winding \(L^{-1}\E[\sum_{\abs{\cC} \ge \rho V} W_{\cC,i}^2]\) converges uniformly for \(\rho \in [0,1]\) to \(\kappa\max(1 - \rho/\theta, 0)^2\).

  \item \emph{Machine-checked proofs (Appendix~\ref{app:verification}).}
  Every theorem and proposition in Sections~\ref{sec:model}--\ref{sec:winding} is proved unconditionally from first principles in Lean~4.36.0; Appendix~\ref{app:verification} provides the full concordance and records independent verification by two proof kernels.
\end{enumerate}

\subsection{Scope and relation to prior work}\label{subsec:intro-scope}

In dimensions \(d \ge 3\), Quitmann and Taggi~\cite{Quitmann2023} established macroscopic loops in a broad class of interacting lattice loop models, including a modified grand-canonical Bose gas with single-step spatial connections. A complementary benchmark is nearest-neighbor random interchange, where independent Poisson clocks swap particle labels across edges: Elboim and Sly~\cite{ElboimSly} proved the existence of infinite cycles on \(\Z^d\) for \(d \ge 5\) at sufficiently large times, and Klippel~\cite{Klippel2026} extended this to all \(d \ge 3\) while showing on tori that the ranked cycle lengths normalized by volume converge in distribution to \(\PD(1)\) scaled by the infinite-cycle density. In the canonical soft-core Bose--Hubbard model~\eqref{eq:intro-Hphys}, by contrast, nearest-neighbor exchanges proceed through virtual doubly occupied intermediate states and trajectory weights depend on local occupation histories throughout the full imaginary-time path.

For the same unit-filling canonical Hamiltonian~\eqref{eq:intro-Hphys}, earlier work established coexistence of \(P_- > 0\) with exponential decay of one-body correlations and stiffness~\cite{MisakiCycles}, followed by a linear lower bound on \(I_L\) with exponential cancellation in \(I_L + J_L\)~\cite{MisakiWinding}. However, those earlier results fixed a large exchange time \(s\) and required \(t/U\) to lie below a threshold that could depend on \(s\). Here, temperature-independent conditions \(g \ge G\) and \(s = 2v/g \ge \sigma\) cover the entire interval \([G, 2v/\sigma]\) along each sufficiently cold isotherm, enabling the fixed-temperature endpoint separation~\eqref{eq:intro-chain} as well as the full \(\theta\,\PD(1)\) cycle law, the exact isotropic winding limit \(\kappa\), and the macroscopic winding-length profile.

All threshold constants (\(10^{19}\), \(2^{45}\), \(\sigma \ge 2048\), \(2v/\log(9/7)\)) are rigorous sufficient bounds rather than sharp critical values; in particular, we do not locate the numerical Mott transition \(U_c/t \approx 29.34\)~\cite{Capogrosso2007} or determine phase boundaries at moderate fixed temperatures such as \(\beta t = 4\). Our endpoint comparison~\eqref{eq:intro-chain} orders the \emph{suprema} of the positive sets: we do not prove uniqueness of the superfluid or cycle-percolation transition points, exclude re-entrant behavior inside the white transition windows of Figure~\ref{fig:overview}(a), establish ordinary convergence of \(Y_L\) across all weak couplings between \(0\) and \(10^{19}\), or identify the first vanishing point of \(Y_+\) moving upward from \(g = 0\). Finally, our winding-length profile gives the exact macroscopic limit of \(L^{-1}\E[\sum_{\cC} W_{\cC,i}^2 \varphi(\abs{\cC}/V)]\), but conditioning individual cycle windings on prescribed exact integer cycle lengths remains open.

Section~\ref{sec:model} defines the canonical lattice model, path-integral representation, and finite-volume identities. Section~\ref{sec:separation} establishes the fixed-temperature endpoint separation, three certified regimes, cooling asymptotics, and nonanalyticity. Section~\ref{sec:cycles} proves ordinary cycle-mass limits, \(L^p\) concentration, \(P_{2,L} \to \theta^2/2\), successor permutation laws, \(\theta\,\PD(1)\) weak convergence, and the uniform cycle-length law. Section~\ref{sec:winding} establishes the current bounds, growth exponents, removal of logarithmic factors, isotropic winding limits~\eqref{eq:intro-kappa}, and macroscopic winding-length profile. Section~\ref{sec:discussion} discusses physical mechanisms, experimental connections, and open questions. The standalone Apache-2.0 Lean~4.36.0 formalization is publicly available on GitHub (\url{https://github.com/takkyu2/bh-fixed-t-separation-lean}) and archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25768949}{doi:10.5281/zenodo.25768949}); Appendix~\ref{app:verification} lists the formal proofs and summarizes their verification.

%% file: model.tex
\section{Canonical Model and Fundamental Identities}\label{sec:model}

We formulate the three-dimensional Bose--Hubbard model directly in the labeled canonical representation on finite cubic tori, construct its uniformized path-integral probability law, and establish the finite-volume Peierls response and cycle-tail identities that underpin the entire paper.

\subsection{Hamiltonian and labeled canonical projection}\label{subsec:model-ham}

Fix an integer side length \(L \in \Nat\) and set \(V := L^3\). Define the finite cubic site set \(\Lambda_L := \{0,\dots,L-1\}^3\) (so \(\Lambda_0 = \varnothing\) and \(\abs{\Lambda_L} = L^3\) for every \(L \ge 0\)), which for every \(L \ge 1\) is identified with the periodic simple cubic torus \((\Z/L\Z)^3\) equipped with the periodic \(\ell^1\) graph distance
\begin{equation}\label{eq:model-dist}
  d_L(x,y) := \sum_{i=1}^{3} \min\bigl(\abs{x_i - y_i},\; L - \abs{x_i - y_i}\bigr),
  \qquad x,y \in \Lambda_L.
\end{equation}
Each site \(x \in \Lambda_L\) carries six oriented nearest-neighbor edges \(e = (x, i, s)\) indexed by coordinate axis \(i \in \{1,2,3\}\) and orientation \(s \in \{+,-\}\): for \(s = +\) the edge moves from \(e^- = x\) to \(e^+ = x + e_i\) (modulo \(L\)) with signed step \(\epsilon_i(e) = +1\), while for \(s = -\) it moves from \(e^- = x + e_i\) to \(e^+ = x\) with signed step \(\epsilon_i(e) = -1\); edges along axes \(j \ne i\) have \(\epsilon_i(e) = 0\). For every \(L \ge 3\), oriented edges are in bijection with ordered nearest-neighbor pairs at \(d_L(x,y) = 1\), so no bond is double-counted.

To work directly in the canonical sector of \(N = V = L^3\) identical bosons with no local occupation cutoff, let \(\Omega_L^{\mathrm{cfg}} := \Lambda_L^N\) denote the finite set of labeled particle configurations \(x : \{1,\dots,N\} \to \Lambda_L\) (a singleton at \(L = 0\)), let \(n_a(x) := \#\{j : x(j) = a\}\) be the occupation of site \(a \in \Lambda_L\), and let
\begin{equation}\label{eq:model-pairs}
  U_{\mathrm{int}}(x) := \sum_{a \in \Lambda_L} \frac{n_a(x)\bigl(n_a(x) - 1\bigr)}{2}
\end{equation}
count unordered on-site particle pairs. For each oriented edge \(e\) with source \(e^-\) and target \(e^+\), define the labeled hopping matrix \(T_e\) on \(\R^{\Omega_L^{\mathrm{cfg}}}\) by
\begin{equation}\label{eq:model-hop}
  (T_e)_{x,y} := \sum_{j=1}^{N} \ind{x(j) = e^-,\; x^{(j \mapsto e^+)} = y},
\end{equation}
where \(x^{(j \mapsto a)}\) moves only label \(j\) to site \(a\). Fixing the hopping energy \(t > 0\) as our unit of energy, set the dimensionless inverse temperature \(v := \beta t > 0\) and dimensionless repulsion \(g := U/t \ge 0\). The unsymmetrized dimensionless Hamiltonian is
\begin{equation}\label{eq:model-H}
  H_L(g) := g\,\operatorname{Diag}(U_{\mathrm{int}}) - \sum_{e} T_e.
\end{equation}
Throughout the paper we denote closing permutations by \(\pi \in S_N\) (reserving \(\sigma\) exclusively for the exchange-time threshold). Summing the matrix exponential \(\ee^{-v H_L(g)}\) over all \(\pi \in S_N\) and dividing by \(N!\) projects onto the completely symmetric \(N\)-boson subspace (with no restriction on single-site occupancy):
\begin{equation}\label{eq:model-Z}
  Z_L(v,g) := \frac{1}{N!}\sum_{\pi \in S_N} \sum_{x \in \Omega_L^{\mathrm{cfg}}}
    \bigl(\ee^{-v H_L(g)}\bigr)_{x,\, x \circ \pi},
  \qquad
  \Prob_{L,v,g}(\pi) := \frac{\sum_{x} (\ee^{-v H_L(g)})_{x,\, x \circ \pi}}{N!\,Z_L(v,g)}.
\end{equation}
For \(g > 0\), we also write \(s := 2v/g = 2\beta t^2/U\) for the dimensionless superexchange time. The one-body density matrix at \(a,b \in \Lambda_L\) is
\begin{equation}\label{eq:model-onebody}
  G_L(v,g; a,b) := \frac{1}{N!\,Z_L(v,g)} \sum_{\pi \in S_N}\sum_{x \in \Omega_L^{\mathrm{cfg}}}
    \bigl(\ee^{-v H_L(g)} M_{a,b}\bigr)_{x,\, x \circ \pi},
\end{equation}
where \((M_{a,b})_{x,y} := \sum_{j=1}^{N} \ind{x(j) = b,\; x^{(j \mapsto a)} = y}\).

\subsection{Uniformized path-integral law and Peierls response}\label{subsec:model-path}

To expand \(\ee^{-v H_L(g)}\) into strictly nonnegative path weights, define the uniformization shift \(S_L(v,g) := v g N^2\). An event is either a diagonal waiting mark \(\varnothing\) or a single-particle hop \((e, j)\). On configuration \(x\), the waiting event has rate \(r_{v,g}(x, \varnothing) := S_L(v,g) - v g U_{\mathrm{int}}(x) \ge 0\) and leaves \(x\) unchanged, while a hop \((e,j)\) has rate \(v\) if \(x(j) = e^-\) (and \(0\) otherwise) and advances \(x\) to \(x^{(j \mapsto e^+)}\). A history of word length \(n \in \Nat\) is a triple \(h = (\pi, x, w)\) consisting of a permutation \(\pi \in S_N\), an initial configuration \(x\), and a sequence \(w = (e_1,\dots,e_n)\) of \(n\) events. Letting \(W_{v,g}(x,w)\) be the ordered product of event rates along the trajectory starting at \(x\) and ending at \(x_w\), the history weight is
\begin{equation}\label{eq:model-mass}
  m_{v,g}(h) := \frac{\ee^{-S_L(v,g)}}{N!\,Z_L(v,g)}\,\frac{W_{v,g}(x,w)}{n!}\,\ind{x_w = x \circ \pi}.
\end{equation}

For any event word \(w\) and axis \(i \in \{1,2,3\}\), an event crosses the periodic boundary seam at coordinate \(L - 1 \leftrightarrow 0\) with signed value \(\chi_i(e,j) := \epsilon_i(e)\,\ind{x_i(e) = L - 1}\) (and \(0\) for waiting marks). The total winding number \(W_i(w)\) and the individual winding number \(W_{\cC,i}(w)\) and lifted displacement \(\Delta_{\cC,i}(w)\) of a cycle \(\cC\) of \(\pi\) are
\begin{equation}\label{eq:model-winding}
  W_i(w) := \sum_{a=1}^{n} \chi_i(w_a),
  \qquad
  W_{\cC,i}(w) := \sum_{j \in \cC} \sum_{a=1}^{n} \chi_i^{(j)}(w_a),
  \qquad
  \Delta_{\cC,i}(w) := \sum_{j \in \cC} \sum_{a=1}^{n} \epsilon_i^{(j)}(w_a),
\end{equation}
where \(\chi_i^{(j)}\) and \(\epsilon_i^{(j)}\) retain only hops of particle label \(j\). Summing over all word lengths \(n \ge 0\) defines the total, self, squared-self, and ordered cross-winding moments:
\begin{equation}\label{eq:model-moments}
\begin{aligned}
  W_{2,L}(v,g,i) &:= \sum_{n=0}^{\infty} \sum_{h} m_{v,g}(h)\,W_i(w)^2, \\
  I_L(v,g,i) &:= \sum_{n=0}^{\infty} \sum_{h} m_{v,g}(h)\sum_{\cC} W_{\cC,i}(w)^2, \\
  I_{2,L}(v,g,i) &:= \sum_{n=0}^{\infty} \sum_{h} m_{v,g}(h)\biggl(\sum_{\cC} W_{\cC,i}(w)^2\biggr)^{\!2}, \\
  J_L(v,g,i) &:= \sum_{n=0}^{\infty} \sum_{h} m_{v,g}(h)\sum_{\cC}\sum_{\cD \ne \cC} W_{\cC,i}(w) W_{\cD,i}(w),
\end{aligned}
\end{equation}
and the dimensionless helicity modulus is \(Y_L(v,g,i) := W_{2,L}(v,g,i)/(v L)\) (with the standard totalized real-division convention \(a/0 := 0\), so \(Y_0 = 0\) at \(L = 0\); the same algebraic formulas extend formally to all \(v, g \in \R\), which is used only when stating all-real Borel measurability in Theorem~\ref{thm:cooling-measure}). Under a uniform Peierls phase \(\varphi / L\) per forward hop along axis \(i\), the twisted Hamiltonian is
\begin{equation}\label{eq:model-twisted}
  H_L^{(i)}(g, \varphi) := g\,\operatorname{Diag}(U_{\mathrm{int}})
    - \sum_{e} \ee^{\ii (\varphi / L) \epsilon_i(e)} T_e,
\end{equation}
with symmetric-sector twisted partition function \(Z_L^{(i)}(v,g,\varphi) := (N!)^{-1}\sum_{\pi,x} (\ee^{-v H_L^{(i)}(g,\varphi)})_{x, x\circ\pi}\) and dimensionless free energy \(F_{i,L}(v,g,\varphi) := -v^{-1}\log \operatorname{Re} Z_L^{(i)}(v,g,\varphi)\).

\begin{theorem}[Canonical normalization and path measure]\label{thm:canonical}
For every integer \(L \ge 0\), every \(v > 0\), and every \(g \ge 0\), the torus has \(\abs{\Lambda_L} = L^3\), every labeled configuration satisfies \(\sum_{a \in \Lambda_L} n_a(x) = L^3\), and every site \(a \in \Lambda_L\) admits a fully piled configuration with \(n_a(x) = L^3\). Moreover, \(Z_L(v,g) > 0\), the permutation weights \(\Prob_{L,v,g}(\pi)\) are nonnegative and sum to \(1\), the path weights \(m_{v,g}(h)\) are nonnegative and satisfy
\begin{equation}\label{eq:canonical-sums}
  \sum_{n=0}^{\infty}\sum_{h} m_{v,g}(h) = 1,
  \qquad
  \sum_{n=0}^{\infty}\sum_{x,w} m_{v,g}(\pi, x, w) = \Prob_{L,v,g}(\pi)
  \quad (\forall \pi \in S_N),
\end{equation}
and the exponential word-length series \(\sum_{n=0}^{\infty} 4^n \sum_{h} m_{v,g}(h)\) converges.
\end{theorem}

\begin{theorem}[Winding decomposition and exact Peierls curvature]\label{thm:response}
For every integer \(L \ge 3\), every \(v > 0\), every \(g \ge 0\), and every axis \(i \in \{1,2,3\}\):
\begin{enumerate}
  \item On every history \(h = (\pi, x, w)\) with \(m_{v,g}(h) \ne 0\), each cycle \(\cC\) of \(\pi\) obeys \(\Delta_{\cC,i}(w) = L\,W_{\cC,i}(w)\), and \(\sum_{\cC} W_{\cC,i}(w) = W_i(w)\).
  \item For every \(\varphi \in \R\),
  \begin{equation}\label{eq:cos-char}
    \sum_{n=0}^{\infty} \sum_{h} m_{v,g}(h)\,\cos\bigl(\varphi\,W_i(w)\bigr)
    = \frac{\operatorname{Re} Z_L^{(i)}(v,g,\varphi)}{Z_L(v,g)}.
  \end{equation}
  \item The winding moments obey the exact identity \(I_L(v,g,i) + J_L(v,g,i) = W_{2,L}(v,g,i)\).
  \item The twisted free energy \(F_{i,L}(v,g,\cdot)\) is twice differentiable at \(\varphi = 0\) in the ordinary two-sided sense, with \(F_{i,L}'(0) = 0\), \(F_{i,L}''(0) = W_{2,L}(v,g,i)/v\), and
  \begin{equation}\label{eq:helicity-id}
    Y_L(v,g,i) = \frac{L^2}{L^3}\,F_{i,L}''(0).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Uniformization writes \(-v H_L(g) + S_L(v,g)\mathbf{1}\) as a nonnegative matrix, whose exponential series yields~\eqref{eq:canonical-sums} and the \(4^n\)-dominated tail bound because the total exit rate per configuration is bounded; the singular coupling reparametrization at \(g = 0\) is handled by dominated extension as \(g \downarrow 0\). On every nonzero-mass history, each particle's endpoint after traversing a cycle \(\cC\) shifts back to a permutation of the same sites, forcing the lifted displacement \(\Delta_{\cC,i}\) to be an exact integer multiple of \(L\) equal to \(L\,W_{\cC,i}\). Under the Peierls twist~\eqref{eq:model-twisted}, each closed word \(w\) picks up phase \(\ee^{\ii \varphi W_i(w)}\), whose real part gives~\eqref{eq:cos-char}. Because \(\abs{W_i(w)} \le n\) and \(n, n^2 \le 4^n\), the \(4^n\) majorant justifies differentiating~\eqref{eq:cos-char} term-by-term twice around \(\varphi = 0\), where \(\operatorname{Re} Z_L^{(i)}(0) = Z_L > 0\), yielding~\eqref{eq:helicity-id}.
\end{proof}

\subsection{Cycle-length observables and singleton persistence}\label{subsec:model-cycles}

For a closing permutation \(\pi \in S_N\), let \(\cC(\pi, j)\) denote the cycle containing label \(j\). Define the pair-coincidence fraction and the cycle-length tail fraction above cutoff \(k \in \Nat\):
\begin{equation}\label{eq:model-tail}
  \pi_2(\pi) := \frac{1}{N(N-1)}\sum_{j=1}^{N}\bigl(\abs{\cC(\pi,j)} - 1\bigr),
  \qquad
  F_k(\pi) := \frac{1}{N}\sum_{j=1}^{N}\ind{\abs{\cC(\pi,j)} > k},
\end{equation}
with canonical expectations \(P_{2,L}(v,g) := \E[\pi_2(\pi)]\) and \(T_{k,L}(v,g) := \E[F_k(\pi)]\). Under the same totalized convention, \(\pi_2(\pi) = 0\) and \(P_{2,L} = 0\) for \(L \in \{0, 1\}\) (where \(N < 2\)), while \(F_k(\pi) = 0\) and \(T_{k,L} = 0\) at \(L = 0\); for every \(L \ge 2\), \(N(N-1) > 0\) and \(P_{2,L}\) is the exact probability that two distinct uniformly sampled particle labels belong to the same cycle. Taking the infinite-volume limit along all integers \(L \to \infty\) first, define
\begin{equation}\label{eq:model-limits}
\begin{aligned}
  Y_+(v,g,i) &:= \limsup_{L\to\infty} Y_L(v,g,i), &
  P_-(v,g) &:= \liminf_{L\to\infty} P_{2,L}(v,g), \\
  \theta_+(v,g) &:= \inf_{k \in \Nat} \limsup_{L\to\infty} T_{k,L}(v,g), &
  \theta_-(v,g) &:= \inf_{k \in \Nat} \liminf_{L\to\infty} T_{k,L}(v,g).
\end{aligned}
\end{equation}
Notice that \(k \mapsto T_{k,L}\) is nonincreasing, so the infimum over \(k\) coincides with the limit as \(k \to \infty\). The next two propositions record exact finite-volume relations between \(P_{2,L}\) and \(T_{k,L}\) and show that singleton cycles never disappear completely at any finite parameter point.

\begin{proposition}[Exchange-mass identities and ordering]\label{prop:exchange-mass}
For every \(v > 0\) and \(g \ge 0\):
\begin{enumerate}
  \item For every integer \(L \ge 3\), \(\sum_{k=0}^{L^3-1} T_{k,L}(v,g) = 1 + (L^3 - 1) P_{2,L}(v,g)\), and for every \(k \in \Nat\),
  \begin{equation}\label{eq:pair-tail-bound}
    P_{2,L}(v,g) \le T_{k,L}(v,g) + \frac{k}{L^3}.
  \end{equation}
  \item As \(k \to \infty\), \(\liminf_{L\to\infty} T_{k,L} \to \theta_-(v,g)\) and \(\limsup_{L\to\infty} T_{k,L} \to \theta_+(v,g)\).
  \item The limiting quantities obey \(P_-(v,g) \le \theta_-(v,g) \le \theta_+(v,g)\) and \(\limsup_{L\to\infty} P_{2,L}(v,g) \le \theta_+(v,g)\).
\end{enumerate}
\end{proposition}

\begin{proposition}[Persistence of singleton cycles]\label{prop:finite-cycles}
For every \(v \ge 0\) and \(g \ge 0\), set \(x(v,g) := (1 + \ee^{2vg + 6v})^{-1} \in (0, 1)\). Then for every integer \(L \ge 3\),
\begin{equation}\label{eq:finite-cycles}
  T_{1,L}(v,g) \le 1 - x(v,g),
  \qquad
  \theta_+(v,g) \le 1 - x(v,g) < 1.
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
For Proposition~\ref{prop:exchange-mass}, summing \(\ind{\abs{\cC(\pi,j)} > k}\) over \(k = 0,\dots,N-1\) produces \(\abs{\cC(\pi,j)}\), yielding the finite-volume identity, while splitting the sum in \(\pi_2(\pi)\) according to whether \(\abs{\cC(\pi,j)} > k\) gives~\eqref{eq:pair-tail-bound}; taking \(L \to \infty\) first and then \(k \to \infty\) gives the ordering. For Proposition~\ref{prop:finite-cycles}, comparing the sum over closing permutations fixing a distinguished particle label \(j_0\) against the full permutation sum via a diagonal interaction lower bound on the spatially averaged one-particle trace shows that a fixed label has probability at least \(x(v,g)\) of forming a cycle of length \(1\), bounding \(T_{1,L}\) and hence \(\theta_+\) strictly below \(1\).
\end{proof}

%% file: separation.tex
\section{Fixed-Temperature Phase Separation}\label{sec:separation}

In this section we analyze a single fixed-temperature sweep obtained by fixing a sufficiently large inverse temperature \(v = \beta t > 0\) and varying only the dimensionless repulsion \(g = U/t \ge 0\). We establish the exact behavior at the ideal endpoint \(g = 0\), positive superfluid stiffness at weak coupling, temperature-independent charge localization for \(g \ge 10^{19}\), explicit exponential decay of cycle lengths and winding above \(2v/\log(9/7)\), uniform survival of macroscopic cycles across the intermediate interval \([G, 2v/\sigma]\), strict ordering of the positive-set endpoints, full relative Lebesgue measure upon cooling, and nonanalyticity of the three order parameters at their upper edges.

\subsection{The ideal endpoint and weak-coupling superfluidity}\label{subsec:sep-weak}

At the noninteracting endpoint \(g = 0\), the canonical partition function and twisted trace diagonalize directly in the periodic plane-wave basis. For each \(v > 0\) and \(j \in \Nat\), define the three-dimensional single-cycle heat integral
\begin{equation}\label{eq:ideal-term}
  Q_v(j) := \biggl(\frac{1}{2\pi}\int_{0}^{2\pi}
    \exp\bigl(-2v(j+1)(1 - \cos x)\bigr)\,\dd x\biggr)^{\!3},
  \qquad
  \theta_0(v) := 1 - \sum_{j=0}^{\infty} Q_v(j).
\end{equation}
The term \(Q_v(j)\) is the limiting excited-mode heat-trace contribution for cycle length \(j + 1\); in the low-temperature regime \(v \ge 2^{45}\) of Theorem~\ref{thm:ideal}, it coincides with the limiting canonical particle density carried by cycles of length \(j + 1\). For the continuum ideal Bose gas, Chevallier and Krauth~\cite{Chevallier2007} related cycle probabilities on scales \(k \gg L^2\) to off-diagonal long-range order and analyzed the distribution of the longest cycles, and for periodic ideal Bose gases above the critical density in \(d > 2\), Sun~\cite{Sun2026} established a joint limit for macroscopic cycle lengths and windings in which, conditioned on the limiting lengths, the rescaled windings are independent centered Gaussians with variances proportional to those lengths. In the canonical lattice model we establish the following exact endpoint identities directly for every \(v \ge 2^{45}\) and arbitrary subvolume cutoffs \(k_L \to \infty\) with \(k_L/L^3 \to 0\).

\begin{theorem}[Exact ideal Bose gas endpoint]\label{thm:ideal}
For every \(v \ge 2^{45}\), the series \(\sum_{j=0}^{\infty} Q_v(j)\) converges and \(31/32 \le \theta_0(v) < 1\). At \(g = 0\), the canonical unit-filling Bose gas satisfies:
\begin{enumerate}
  \item \(\theta_-(v,0) = \theta_+(v,0) = \theta_0(v)\), and for every fixed \(k \in \Nat\),
  \begin{equation}\label{eq:ideal-fixed}
    \lim_{L\to\infty} T_{k,L}(v,0) = 1 - \sum_{j=0}^{k-1} Q_v(j).
  \end{equation}
  \item For every sequence \(k_L \to \infty\) with \(k_L / L^3 \to 0\) (and in particular for \(k_L = L^2\)), \(\lim_{L\to\infty} T_{k_L, L}(v,0) = \theta_0(v)\).
  \item \(\lim_{L\to\infty} P_{2,L}(v,0) = \theta_0(v)^2 / 2\), so \(0 \in \cM_v\).
  \item Along every axis \(i \in \{1,2,3\}\), \(0 \in \cS_v^{(i)}\), \(\lim_{L\to\infty} Y_L(v,0,i) = 2\,\theta_0(v)\), and for every integer \(L \ge 0\),
  \begin{equation}\label{eq:ideal-Jzero}
    J_L(v,0,i) = 0,
    \qquad
    I_L(v,0,i) = W_{2,L}(v,0,i),
    \qquad
    \lim_{L\to\infty}\frac{I_L(v,0,i)}{L} = 2 v\,\theta_0(v).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Distinguishing one cycle of length \(j + 1\) and summing the remaining \(N - (j + 1)\) particles over all permutations reduces the canonical trace to a plane-wave expansion in which the excited-mode heat trace per site is bounded by \(1000 / (v(j+1)^{3/2})\), ensuring dominated convergence to \(Q_v(j)\) and \(31/32 \le \theta_0(v) < 1\) for \(v \ge 2^{45}\). The normalized zero-mode occupation fraction \(N_0 / V\) concentrates in \(L^2\) around \(\theta_0(v)\), giving~\eqref{eq:ideal-fixed}, moving-cutoff convergence, and \(P_{2,L} \to \theta_0(v)^2/2\). Spatial reflection acting on a single cycle preserves the free heat kernel while reversing that cycle's winding sign, forcing \(J_L = 0\) identically at every \(L\), and differentiating the single-cycle twisted heat kernel gives \(Y_L \to 2\theta_0(v)\).
\end{proof}

For weakly repulsive bosons on the simple cubic lattice, Sankovich~\cite{Sankovich2018} used an infrared bound to derive a sufficient condition for zero-mode condensation at low temperature and small chemical potential in the grand-canonical ensemble. At fixed canonical particle number we require a lower bound on the curvature of the twisted free energy, which holds across an explicit weak-coupling window that expands downward as \(v\) grows.

\begin{theorem}[Weak-coupling superfluid window]\label{thm:weak}
For every \(v \ge 2^{45}\), every \(g \in [2^{-27}, 2^{-26}]\), and every axis \(i \in \{1,2,3\}\), every integer side length \(L \ge 3\) satisfies
\begin{equation}\label{eq:weak-window}
  \frac{161}{100} \le Y_L(v,g,i) \le 2.
\end{equation}
Consequently, \(\liminf_{L\to\infty} Y_L(v,g,i) \ge 161/100\) and \(g \in \cS_v^{(i)}\). More generally, for every \(v \ge 2^{45}\), every \(g \in [2^{18}/v, 2^{-26}]\), and every axis \(i\), \(\liminf_{L\to\infty} Y_L(v,g,i) \ge 161/100\).
\end{theorem}

\begin{proof}[Proof outline]
Identifying the labeled twisted canonical partition function \(Z_L^{(i)}(v,g,\varphi)\) with the canonical trace in the occupation-number Fock basis at unit density \(N/L^3 = 1\), the finite-volume stiffness lower bound established in~\cite{MisakiBEC} yields \(Y_L \ge 161/100\) whenever \(0 < g \le 2^{-26}\) and \(v^{-1} \le g / 2^{18}\), while the all-coupling diamagnetic upper bound \(Y_L \le 2\) holds for all \(v, g > 0\) and \(L \ge 3\).
\end{proof}

\subsection{Strong-coupling charge decay and the explicit logarithmic bound}\label{subsec:sep-strong}

Above a temperature-independent repulsion threshold \(g \ge 10^{19}\), the one-body density matrix and superfluid stiffness decay exponentially at every \(v \ge 1\) (reflecting the bare energy cost \(U\) of a doublon--holon pair at unit filling). At still larger repulsion \(g \ge 2v/\log(9/7)\), the superexchange time \(s = 2v/g \le \log(9/7)\) falls below a sufficient subcritical comparison bound, freezing both macroscopic cycles and individual-cycle winding.

\begin{theorem}[Temperature-independent insulating phase and coarse freeze]\label{thm:strong}
The strong-coupling regime satisfies both of the following decay bounds:
\begin{enumerate}
  \item For every \(v \ge 1\) and every \(g \ge 10^{19}\), there exist constants \(A, c > 0\) (depending on \(v, g\)) such that for every integer \(L \ge 3\), all sites \(x, y \in \Lambda_L\), and every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:strong-charge}
    \abs{G_L(v,g; x, y)} \le A\,\ee^{-c\,d_L(x,y)},
    \qquad
    0 \le Y_L(v,g,i) \le A\,\ee^{-c L},
  \end{equation}
  and hence \(\lim_{L\to\infty} Y_L(v,g,i) = 0\).
  \item There exist universal constants \(v_0 \ge 2^{45}\) and \(C, A > 0\) such that for every \(v \ge v_0\):
  \begin{itemize}
    \item for every \(g \ge 384 v\), every \(L \ge 3\), and every \(k \in \Nat\), \(T_{k,L}(v,g) \le C\,\ee^{-k/4}\) and \(P_{2,L}(v,g) \le 5 C / L^3\), so \(\theta_+(v,g) = \theta_-(v,g) = 0\), \(P_{2,L}(v,g) \to 0\), and \(Y_L(v,g,i) \to 0\);
    \item for every \(g \ge 480 v\), every \(L \ge 3\), and every axis \(i\), \(0 \le I_L(v,g,i)\), \(0 \le W_{2,L}(v,g,i)\), and \(I_L(v,g,i) + W_{2,L}(v,g,i) \le A\,\ee^{-L/40}\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit logarithmic localization bound]\label{thm:logarithmic}
There exist universal constants \(v_0 \ge 2^{45}\) and \(A, c, d > 0\) such that for every \(v \ge v_0\) and every \(g \ge 2v/\log(9/7)\):
\begin{enumerate}
  \item For every integer \(L \ge 3\) and every \(k \in \Nat\),
  \begin{equation}\label{eq:log-tail}
    T_{k,L}(v,g) \le A\,\ee^{-c k},
    \qquad
    P_{2,L}(v,g) \le \frac{A}{1 - \ee^{-c}}\,\frac{1}{L^3}.
  \end{equation}
  \item \(\theta_+(v,g) = \theta_-(v,g) = 0\), \(\lim_{L\to\infty} P_{2,L}(v,g) = 0\), and \(\lim_{L\to\infty} Y_L(v,g,i) = 0\) for every axis \(i\).
  \item There exists \(C = C(v,g) > 0\) such that for every integer \(L \ge 19\) and every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:log-winding}
    0 \le I_L(v,g,i),
    \qquad
    0 \le W_{2,L}(v,g,i),
    \qquad
    I_L(v,g,i) + W_{2,L}(v,g,i) \le C\,\ee^{-d L}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Theorem~\ref{thm:strong}(1), subdividing the interaction period \(\beta U = v g \ge 4608\) into \(m + 1 \ge 9\) temporal strips of width \(w \in [512, 576]\) and fixing a capped per-hop logarithmic weight of \(33\) allocates \(33/2\) to each active spacetime cell, leaves a positive margin of at least \(11\) after paying \(1 + w/128\), and verifies \(g^{-1} \le 10^{-19} \le \ee^{-36}\), yielding convergent spacetime polymer expansions~\cite{Kotecky1986} and~\eqref{eq:strong-charge} for all \(v \ge 1, g \ge 10^{19}\). For Theorem~\ref{thm:strong}(2), reducing \(v/g \le 1/384\) yields the coarse exponential cycle-length tail \(C\ee^{-k/4}\) and \(P_{2,L} \le 5 C/L^3\), while reducing \(v/g \le 1/480\) yields the coarse winding collapse bound and, after absorbing the polynomial volume prefactors, \(I_L + W_{2,L} \le A\ee^{-L/40}\).

For Theorem~\ref{thm:logarithmic}, isolating the charge-neutral two-hop pieces that interchange two distinct particles shows that when \(2v/g \le \log(9/7)\), increasing bond observables of the selected neutral pieces are dominated by a subcritical comparison model with nearest-neighbor open-bond parameter \(2/9\), with exceptional charged-defect activities controlled separately. To beat the naive degree bound \(5 \times (2/9) > 1\) on the three-dimensional simple cubic lattice, we track memory-seven self-avoiding geodesic prefixes under cubic symmetry reduction and construct a finite 2,358-state positive integer subeigenvector witness certifying contraction by at most \(9999/10000\) per step (verified by exact integer arithmetic; see Appendix~\ref{app:verification}). Iterated finite-radius geodesic exploration then yields exponential volume-and-excess moments and~\eqref{eq:log-tail} for all \(L \ge 19\) (extended to \(3 \le L < 19\) by adjusting the prefactor \(A\)), while observing that a cycle cannot wind if its extended spatial projection misses even one coordinate slice combines with fourth hop-moment bounds to yield~\eqref{eq:log-winding}.
\end{proof}

\subsection{Strict endpoint separation and nonanalytic edges}\label{subsec:sep-main}

To certify the intermediate normal exchange-cycle regime across \([G, 2v/\sigma]\), define for fixed \(v > 0\) and axis \(i \in \{1,2,3\}\) the normal exchange set
\begin{equation}\label{eq:normal-set}
  \cN_v^{(i)} := \bigl\{g > 0 : Y_+(v,g,i) = 0 \text{ and } P_-(v,g) > 0\bigr\}.
\end{equation}
We first record uniform finite-volume mass lower bounds across the entire strong-exchange interval \([G, 2v/\sigma]\), then state the unified fixed-temperature separation theorem (combining extremal and ordinary-limit endpoints with the cycle and winding laws proved in Sections~\ref{sec:cycles} and~\ref{sec:winding}), followed by relative measure, cooling asymptotics, and nonanalyticity at all three upper endpoints.

\begin{proposition}[Uniform finite-volume cycle mass across the strong-exchange interval]\label{prop:common-mass}
There exist universal constants \(\sigma \ge 2048\), \(G \ge 1\), \(v_0 \ge 2^{45}\), and a positive integer \(A \ge 1\) such that for every \(v \ge v_0\), \(2 G \le 2v/\sigma\), and:
\begin{enumerate}
  \item For all sufficiently large integers \(L\) (independent of \(v\) and \(g\)), simultaneously for every \(v \ge v_0\) and every \(g \in [G, 2v/\sigma]\),
  \begin{equation}\label{eq:common-mass}
    T_{L^2, L}(v,g) \ge \frac{31}{32},
  \end{equation}
  and at each such \((v, g)\), \(\theta_-(v,g) \ge 31/32\), \(\theta_+(v,g) \ge 31/32\), \(Y_+(v,g,i) = 0\), and \(Y_L(v,g,i) \to 0\) for all axes \(i\).
  \item For all sufficiently large integers \(L\), simultaneously for every \(v \ge v_0\) and every \(g \in [G, 2v/\sigma]\), setting \(d_L := A(\lfloor \log_2 L \rfloor + 1)\),
  \begin{equation}\label{eq:log-mass}
    T_{\lfloor L^3 / d_L \rfloor, L}(v,g) \ge \frac{31}{32},
    \qquad
    P_{2,L}(v,g) \ge \frac{31}{64\,d_L}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{theorem}[Unified fixed-temperature phase separation]\label{thm:ordinary-sep}
There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), \(v_0 \ge 2^{45}\), and \(c, A, B, b, d > 0\) such that for every fixed inverse temperature \(v \ge v_0\), we have \(2 G \le 2v/\sigma\) and the following five statements hold simultaneously:
\begin{enumerate}
  \item \emph{Strict ordering of extremal and ordinary-limit endpoints.} For every coordinate axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:sep-chain}
    \frac{1}{2^{26}} \le u_Y^+ \le 10^{19} \le G < \frac{2v}{\sigma}
    \le u_P^{\mathrm{ord}} \le u_P^- \le u_\theta^{\mathrm{ord}} = u_\theta^+
    \le \frac{2v}{\log(9/7)},
  \end{equation}
  with \(0 \le u_Y^{\mathrm{ord}} \le u_Y^+\). In particular, in physical units with any hopping \(t > 0\), \(t\,u_Y^+ < t\,u_P^{\mathrm{ord}}\) (and \(t\,u_Y^+ < t\,u_P^-\)).
  \item \emph{Weak-coupling superfluid stiffness.} For every \(g \in [2^{18}/v, 2^{-26}]\) and every axis \(i\), \(\liminf_{L\to\infty} Y_L(v,g,i) \ge 161/100\).
  \item \emph{Strong-coupling ordinary limits and vanishing stiffness.} For every \(g \ge G\), every fixed \(k \in \Nat\) admits an ordinary limit \(f(k) = \lim_{L\to\infty} T_{k,L}(v,g)\) satisfying \(\lim_{k\to\infty} f(k) = \theta_-(v,g) = \theta_+(v,g)\), and \(\lim_{L\to\infty} Y_L(v,g,i) = 0\) for every axis \(i\).
  \item \emph{Intermediate normal exchange-cycle phase.} For every \(g \in [G, 2v/\sigma]\), writing \(\theta = \theta_-(v,g) = \theta_+(v,g)\), we have \(31/32 \le \theta < 1\), \(g \in \cN_v^{(i)}\) and \(Y_L(v,g,i) \to 0\) for all \(i\),
  \begin{equation}\label{eq:sep-mid}
    \lim_{L\to\infty} P_{2,L}(v,g) = \frac{\theta^2}{2} \ge \frac{961}{2048},
    \qquad
    \lim_{L\to\infty} \E\bigl[\abs{F_{L^2}(\pi) - \theta}^p\bigr] = 0
    \quad (\forall p > 0),
  \end{equation}
  the ranked normalized cycle lengths converge weakly in \(\ell^p\) to \(\theta\,\PD(1)\) for every \(p > 1\) (Theorem~\ref{thm:ranked}), and for all sufficiently large \(L\) and every axis \(i\),
  \begin{equation}\label{eq:sep-mid-wind}
    \frac{I_L}{L} \ge c\,\frac{2v}{g},
    \qquad
    \frac{J_L}{L} \le -c\,\frac{2v}{g},
    \qquad
    \frac{I_L - J_L}{v L} \ge \frac{4c}{g},
    \qquad
    0 \le W_{2,L} \le A\,\ee^{-L},
  \end{equation}
  with \(\lim_{L\to\infty} J_L(v,g,i)/I_L(v,g,i) = -1\).
  \item \emph{High-repulsion localized phase.} For every \(g \ge 2v/\log(9/7)\), \(\theta_-(v,g) = \theta_+(v,g) = 0\), \(P_{2,L}(v,g) \to 0\), \(Y_L(v,g,i) \to 0\), the uniform bounds \(T_{k,L} \le B\,\ee^{-b k}\) and \(P_{2,L} \le (B/(1 - \ee^{-b}))/L^3\) hold for all \(L \ge 3\), and there exists \(C = C(v,g) > 0\) such that \(0 \le I_L, W_{2,L}\) and \(I_L + W_{2,L} \le C\,\ee^{-d L}\) for all \(L \ge 19\) and all axes \(i\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Relative measure and cooling asymptotics]\label{thm:cooling-measure}
The fixed-temperature normal exchange phase exhibits the following measure and cooling properties:
\begin{enumerate}
  \item \emph{Diverging endpoint ratio.} Along every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:cooling-ratio}
    \lim_{v\to\infty} \frac{u_P^-(v)}{u_Y^+(v,i)} = +\infty.
  \end{equation}
  \item \emph{Full relative Lebesgue measure and compact-band uniformity.} There exist universal constants \(S \ge 2048\), \(G \ge 1\), and \(A > 0\) such that under the formal all-real extension of Section~\ref{sec:model}, \(\cN_v^{(i)}\) is Borel measurable for every \(v \in \R\) and axis \(i\), and
  \begin{equation}\label{eq:measure-one}
    \lim_{v\to\infty}\frac{\operatorname{Leb}\bigl(\cN_v^{(i)} \cap [0, 2v/S]\bigr)}{2v/S} = 1.
  \end{equation}
  Furthermore, for every \(B \ge S\) there exist \(v_0(B) \ge 2^{45}\) and \(c(B), p(B) > 0\) such that for all \(v \ge v_0(B)\), \(2G \le 2v/B\), and every \(g \in [2v/B, 2v/S]\) satisfies \(P_- \ge p(B)\), \(\theta_\pm \ge 31/32\), \(g \in \cN_v^{(i)}\), \(Y_L \to 0\), \(J_L/I_L \to -1\), and eventually \(T_{L^2,L} \ge 31/32\), \(I_L/L \ge c(B)(2v/g)\), \(J_L/L \le -(c(B)/2)(2v/g)\), and \(0 \le W_{2,L} \le A\,\ee^{-L}\).
  \item \emph{Ordinary exchange phase and arbitrary cycle-mass saturation.} For \(v, c \in \R\), define \(\cE_v(c)\) as the set of couplings \(g > 0\) at which there exist \(\theta \in [31/32, 1)\) and \(\kappa\) satisfying both \(\kappa > 0\) and \(\kappa \ge c(2v/g)\) such that there exists \(f : \Nat \to \R\) with \((\forall k,\, \lim_{L\to\infty} T_{k,L} = f(k)) \land (\lim_{k\to\infty} f(k) = \theta)\), \(P_{2,L} \to \theta^2/2\), and along all three axes \(Y_L \to 0\), \(I_L/L \to \kappa\), \(J_L/L \to -\kappa\), and \((I_L - J_L)/(v L) \to 2\kappa/v\). Then there exist common constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), \(v_0 \ge 2^{45}\), and \(c > 0\) such that \(\cE_v(c)\) is Borel measurable with \(\cE_v(c) \subseteq \cN_v^{(i)}\) for every \(v \in \R\) and axis \(i\), while for every \(v \ge v_0\), \([G, 2v/\sigma] \subseteq \cE_v(c)\) and \(\operatorname{Leb}(\cE_v(c) \cap [0, 2v/\sigma])/(2v/\sigma) \ge 1 - G/(2v/\sigma) \to 1\) as \(v \to \infty\). Moreover, there exists a single universal \(c > 0\) such that for every tolerance \(\eta > 0\), there exist \(\sigma_\eta \ge 2048\), \(G_\eta \ge 10^{19}\), and a positive integer \(A_\eta \in \Nat_{>0}\) satisfying: (i)~for all sufficiently large \(L\) (independent of \(v, g\)), simultaneously for every \(v > 0\) and \(g \ge G_\eta\) with \(2v/g \ge \sigma_\eta\), \(T_{\lfloor L^3 / (A_\eta(\lfloor \log_2 L\rfloor + 1))\rfloor, L}(v,g) \ge 1 - \eta\); (ii)~every such \((v, g)\) obeys \(g \in \cE_v(c)\), \(\theta_-(v,g) \ge 1 - \eta\), and \(P_-(v,g) \ge 1/2 - \eta\); and (iii)~the saturation set
  \[
    E_{v,\eta} := \bigl\{g \in \cE_v(c) : \theta_-(v,g) \ge 1 - \eta,\; P_-(v,g) \ge \tfrac{1}{2} - \eta\bigr\}
  \]
  is Borel measurable for every \(v \ge 0\) and satisfies \(\lim_{v\to\infty} \operatorname{Leb}(E_{v,\eta} \cap [0, 2v/\sigma_\eta])/(2v/\sigma_\eta) = 1\).
  \item \emph{Thermodynamic limit followed by cooling.} For any repulsion trajectory \(g(v)\) satisfying \(g(v) \to \infty\) and \(2v/g(v) \to \infty\) as \(v \to \infty\) (for instance \(g(v) = \sqrt{v}\)),
  \begin{equation}\label{eq:full-cooling}
    \theta_\pm\bigl(v, g(v)\bigr) \to 1,
    \qquad
    P_-\bigl(v, g(v)\bigr) \to \frac{1}{2},
    \qquad
    \liminf_{L\to\infty}\frac{I_L(v, g(v), i)}{L} \to +\infty,
  \end{equation}
  while for every sufficiently large \(v\) and every axis \(i\), \(\lim_{L\to\infty} Y_L(v, g(v), i) = 0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Nonanalyticity at all three upper endpoints]\label{thm:nonanalytic}
There exists a universal constant \(v_0 \ge 2^{45}\) such that for every fixed \(v \ge v_0\) and every axis \(i \in \{1,2,3\}\), we have \(u_Y^+(v,i) < u_P^-(v) \le u_\theta^+(v)\), and the functions \(g \mapsto Y_+(v,g,i)\), \(g \mapsto P_-(v,g)\), and \(g \mapsto \theta_+(v,g)\) fail to be real-analytic at \(u_Y^+(v,i)\), \(u_P^-(v)\), and \(u_\theta^+(v)\), respectively.
\end{theorem}

\begin{proof}[Proof outline for Proposition~\ref{prop:common-mass} and Theorems~\ref{thm:ordinary-sep}--\ref{thm:nonanalytic}]
To achieve temperature-independent thresholds \((G, \sigma)\) across the entire interval \([G, 2v/\sigma]\), we divide the exchange period \(s = 2v/g\) into \(k\) equal strips whose individual width lies in \([\sigma, 2\sigma]\). Coupling forward and reverse circuits across an arbitrary exterior closing permutation keeps all local test error factors bounded by a single strip width, yielding the uniform lower bound~\eqref{eq:common-mass} on \(T_{L^2,L}\) and, via a spatial binary tree of at most \(O(\log L)\) absorbing leaves, the logarithmic-cutoff bound~\eqref{eq:log-mass}. To lift the finite-volume pair lower bound from \(\Omega(1/\log L)\) to a \(k\)-independent constant \(P_- \ge p > 0\) on the full wedge \(g \ge G, 2v/g \ge \sigma\), we incorporate the strip index into a stacked canonical labeling, control multi-strip rare events and long excursion shells, and absorb the fixed strip-count factor \(k\) into large \(L\) at each fixed \((v, g)\).

Combining this intermediate wedge with Theorems~\ref{thm:ideal}, \ref{thm:weak}, \ref{thm:strong}, and~\ref{thm:logarithmic}, together with the ordinary-limit, concentration, \(\theta\,\PD(1)\), and winding theorems of Sections~\ref{sec:cycles}--\ref{sec:winding}, yields Theorem~\ref{thm:ordinary-sep}. In particular, because every \(g \ge 10^{19}\) admits an ordinary iterated limit \(\theta\) (Theorem~\ref{thm:ordinary-mass}) and \(2v/\sigma > 10^{19}\) lies in \(\cI_v^{\mathrm{ord}}\), any point \(g \in \cI_v\) above \(2v/\sigma\) automatically belongs to \(\cI_v^{\mathrm{ord}}\), giving the exact equality \(u_\theta^{\mathrm{ord}} = u_\theta^+\). Measurability of \(\cN_v^{(i)}\) and \(\cE_v(c)\) follows because ordinary limits coincide with their \(\limsup\)s when they exist, reducing \(\cE_v(c)\) to countable intersections of Borel conditions; shrinking the boundary thickness \(\varepsilon H\) of the auxiliary core cube yields \(T \ge 1 - 14\varepsilon \ge 1 - \eta\) for arbitrary \(\eta > 0\) and hence Theorem~\ref{thm:cooling-measure}. Finally, each of \(Y_+\), \(P_-\), and \(\theta_+\) is nonnegative on \((0, \infty)\), vanishes identically to the right of its strictly positive finite supremum, and takes strictly positive values in every neighborhood of that supremum (possibly at the supremum itself); by the identity principle for real-analytic functions (isolated-zero rigidity), none can be real-analytic at its own upper endpoint, proving Theorem~\ref{thm:nonanalytic}.
\end{proof}

S\"ut\H{o}~\cite{Suto2024} analyzed how the onset of infinite cycles in an interacting continuum Bose gas affects the density dependence of the free energy and the isothermal compressibility. By contrast, Theorem~\ref{thm:nonanalytic} establishes nonanalyticity of the three order-parameter observables \(Y_+\), \(P_-\), and \(\theta_+\) as functions of \(g\) at fixed unit density and temperature, without making any claim about analyticity of the bulk free energy at those endpoints.

%% file: cycles.tex
\section{Cycle-Length Statistics and the Poisson--Dirichlet Limit}\label{sec:cycles}

We now establish the limiting cycle-length statistics of Feynman permutation cycles across the strong-coupling regime. First, for all \(v \ge 1\) and \(g \ge 10^{19}\), every fixed cutoff admits an ordinary thermodynamic limit and self-averages in variance. Second, throughout the temperature-independent strong-exchange wedge \(g \ge G\), \(2v/g \ge \sigma\), we prove \(L^p\) concentration at moving cutoffs, exact convergence \(P_{2,L} \to \theta^2/2\), limiting probabilities \(\theta^r/r!\) for injective all-long \(r\)-label successor events, weak convergence of ranked normalized cycle lengths in every \(\ell^p\) (\(p > 1\)) to \(\theta\,\PD(1)\), and the uniform cycle-length tail and logarithmic count laws.

\subsection{Ordinary cycle-mass limits and concentration}\label{subsec:cycles-mass}

For random interchange started from the identity on a \(d\)-dimensional torus with \(d \ge 3\) at sufficiently large fixed times, Klippel~\cite{Klippel2026} proved that the fraction of sites in cycles longer than \(k_L\) converges in mean square to the infinite-cycle density on \(\Z^d\) whenever \(k_L \to \infty\) and \(k_L/L^d \to 0\). In the canonical Bose--Hubbard model we first establish ordinary fixed-cutoff limits across the entire strong-coupling region \(g \ge 10^{19}\) (including small exchange times), and then control moving cutoffs throughout the strong-exchange wedge.

\begin{theorem}[Ordinary fixed-cutoff limits and strong-coupling concentration]\label{thm:ordinary-mass}
For every \(v \ge 1\) and every \(g \ge 10^{19}\):
\begin{enumerate}
  \item There exists \(f : \Nat \to \R\) such that \(\lim_{L\to\infty} T_{k,L}(v,g) = f(k)\) for every fixed \(k \in \Nat\) and \(\lim_{k\to\infty} f(k) = \theta_-(v,g) = \theta_+(v,g)\).
  \item Writing \(\theta := \theta_-(v,g) = \theta_+(v,g)\), the pair probability obeys \(\limsup_{L\to\infty} P_{2,L}(v,g) \le \theta^2\), and for every fixed \(k \in \Nat\),
  \begin{equation}\label{eq:fixed-var}
    \lim_{L\to\infty} \E\Bigl[\bigl(F_k(\pi) - T_{k,L}(v,g)\bigr)^2\Bigr] = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Moving cutoffs and \(L^p\) concentration]\label{thm:moving-cutoff}
There exist universal constants \(\sigma \ge 2048\) and \(G \ge 10^{19}\) such that for every \(v > 0\) and \(g \ge G\) with \(2v/g \ge \sigma\), setting \(\theta := \theta_-(v,g)\):
\begin{enumerate}
  \item \(31/32 \le \theta = \theta_+(v,g) < 1\) and \(\lim_{L\to\infty} T_{L^2, L}(v,g) = \theta\).
  \item For every sequence \(k_L \to \infty\) for which there exists an integer \(q \ge 1\) with \(k_L^q L \le L^{3q}\) eventually (and in particular for \(k_L = L^2\)),
  \begin{equation}\label{eq:moving-lp}
    \lim_{L\to\infty} T_{k_L, L}(v,g) = \theta,
    \qquad
    \lim_{L\to\infty} \E\Bigl[\abs{F_{k_L}(\pi) - \theta}^p\Bigr] = 0
    \qquad (\forall p > 0).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Theorem~\ref{thm:ordinary-mass}(1), to show that \(T_{k,L}\) is Cauchy in \(L\), it suffices to prove convergence of the expected fraction of particles lying on cycles of each fixed length \(j \ge 1\). Disintegrating a single root particle's cycle of length \(j\) leaves a canonical background of \(N - j\) particles (net charge \(-j\)) coupled to the distinguished cycle by nonnegative contact energy. Using the exponential decay at \(g \ge 10^{19}\), contributions extending beyond distance \(d\) from the root are \(O_{j,v,g}(\ee^{-d})\) uniformly in the background. Removing the charge-\((-j)\) constraint via canonical projection and matching the centered auxiliary chemical potentials of two arbitrary boxes of sides \(L\) and \(P\) inside a common open cube (with shared capacity \(K = \max(L^3, P^3)\)) proves the Cauchy property of \(T_{k,L}\) along all integers \(L \to \infty\), so \(\theta_- = \theta_+\).

For~\eqref{eq:fixed-var}, we first square the fraction \(\phi_j(\pi)\) of labels on cycles of exact length \(j\), handle the diagonal single-cycle contribution, and disintegrate ordered pairs of length-\(j\) cycles into a charge-\((-2j)\) background; for well-separated roots the truncated two-root observables factorize up to controlled errors (removing the localization radii subsequently), while coincident or nearby roots contribute \(O(1/V)\), and inducting on \(k\) via \(F_{k+1} = F_k - \phi_{k+1}\) then forces \(\operatorname{Var}(F_k) \to 0\) and hence \(\limsup P_{2,L} \le \theta^2\). For Theorem~\ref{thm:moving-cutoff}, stopping backward trajectories upon first exiting a fixed radius \(R\) and using the quadratic occupation bound \(\E[\sum_x n_x^2] \le 33 V\) eliminates intermediate cycle mass between large fixed cutoffs \(k_0\) and polynomial subvolume cutoffs \(k_L\) obeying \(k_L^q L \le V^q\); boundedness \(0 \le F_{k_L} \le 1\) upgrades \(L^1\) and variance convergence to every fixed \(p > 0\). (Theorem~\ref{thm:cycle-law} below removes the polynomial condition on \(k_L\) entirely to arbitrary \(k_L \to \infty\) with \(k_L/V \to 0\).)
\end{proof}

\subsection{Exact two-particle coincidence limit \(P_{2,L} \to \theta^2 / 2\)}\label{subsec:cycles-pair}

Because an elementary transposition either merges two distinct cycles or splits one cycle, Schramm~\cite{Schramm2005} used split--merge dynamics to establish the Poisson--Dirichlet limit for random transpositions on the complete graph. On the three-dimensional lattice, Grosskinsky, Lovisolo and Ueltschi~\cite{Grosskinsky2012} gave numerical evidence for the same law in spatial permutations with Gaussian jump weights and proposed a split--merge mechanism driven by contacts between long cycles, while Betz and Ueltschi~\cite{Betz2011} proved a Poisson--Dirichlet limit in a spatial permutation model with annealed point positions.

When the limiting cycle-length frequencies follow the Poisson--Dirichlet law \(\PD(1)\) on a fraction \(\theta\) of the volume, two uniformly sampled distinct labels belong to the same cycle with limiting probability \(\theta^2 \E[\sum_i X_i^2] = \theta^2 / 2\). We prove both inequalities directly in the interacting canonical Bose--Hubbard model.

\begin{theorem}[Exact pair-coincidence limit]\label{thm:pair-limit}
There exist universal constants \(\sigma \ge 2048\) and \(G \ge 10^{19}\) (and \(p > 0\)) such that for every \(v > 0\) and \(g \ge G\) with \(2v/g \ge \sigma\), setting \(\theta := \theta_-(v,g) = \theta_+(v,g) \in [31/32, 1)\):
\begin{equation}\label{eq:pair-limit}
  p \le P_-(v,g) \le \limsup_{L\to\infty} P_{2,L}(v,g) \le \frac{\theta^2}{2},
  \qquad
  \lim_{L\to\infty} P_{2,L}(v,g) = \frac{\theta^2}{2} \ge \frac{961}{2048}.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
The classical uniform split--merge process has \(\PD(1)\) as its unique invariant distribution~\cite{Diaconis2004}, and Ioffe and T\'oth~\cite{Ioffe2020} obtained this process as the limiting cycle-length dynamics for stationary random stirring on a lattice torus. For the upper bound \(\limsup P_{2,L} \le \theta^2/2\) in our interacting model, we introduce a finite-rank occupation switch that swaps the outgoing trajectories of two selected particle ranks at two distinct sites without disturbing co-occupying particles, enabling a quantitative split--merge drift estimate for soft-core bosonic histories. Tracking the change in the number of cycles longer than \(L^2\) across mesoscopic subboxes \(B\) controls the averaged reciprocal-weighted drift \(\E[(2\sum_{\cD} a_{\cD}^2 - (\sum_{\cD} a_{\cD})^2)/d]\), where \(a_{\cD}\) is the local subbox density of cycle \(\cD\) truncated at occupation rank \(C\) and multiplied by the long-cycle indicator \(\ind{\abs{\cD} > L^2}\), \(d := F_m^{(B)} + Z^{-1}\) with site-normalized local density \(F_m^{(B)} := \abs{B}^{-1}\sum_{j : x(j) \in B}\ind{\abs{\cC(\pi,j)} > m}\), and the switch error is governed by an independent tolerance \(\delta > 0\) (scaling as \(C^2(2\delta + 2Z(2\Delta_{m,L} + 2\delta))\), with deterministic cutoff gap \(\Delta_{m,L} := T_{m,L} - T_{L^2,L} = \E[F_m - F_{L^2}]\)). Applying Young's inequality \(2\theta a_{\cD} b_{\cD} \le \theta^2 a_{\cD}^2 / d + d b_{\cD}^2\) with \(b_{\cD} = \abs{\cD}/V\), translation invariance and sampling with replacement give \(\E[d\sum_{\cD} b_{\cD}^2] = \E[(F_m + Z^{-1})(V^{-1} + (1 - V^{-1})\pi_2)]\), which combines with concentration of \(F_m\), the cutoff gap \(\Delta_{m,L}\), and the remaining normalization terms to bound \(\limsup P_{2,L}\); sending \(L \to \infty\), then \(m \to \infty\), setting \(Z = C\), letting \(\delta \downarrow 0\) at fixed \(C\), and finally sending the rank cutoff \(C \to \infty\) yields \(\limsup P_{2,L} \le \theta^2/2\).

For the matching lower bound \(\liminf P_{2,L} \ge \theta^2/2\), we propagate independent random cycle markers along every cycle and bound the squared density discrepancy between overlapping subboxes via a parcel-comparison estimate. The quadratic occupation bound \(\E[\sum_x n_x^2] \le 33 V\) controls rank truncation by \(O(1/C)\), and pinned two-root estimates give uniform local concentration in expectation across eligible subboxes, inverting the split--merge drift to yield \(\liminf P_{2,L} \ge \theta^2/2\).
\end{proof}

\subsection{Successor permutations and the \(\theta\,\PD(1)\) cycle law}\label{subsec:cycles-pd}

To determine the full joint law of macroscopic cycles, fix \(r \in \Nat\) and a permutation \(\tau \in S_r\). Given \(\pi \in S_N\) and an \(r\)-tuple of labels \(X : \{1,\dots,r\} \to \{1,\dots,N\}\), we say that \(X\) \emph{induces successor permutation \(\tau\)} under \(\pi\) if for each \(a \in \{1,\dots,r\}\), the first positive iterate \(\pi^{k+1}(X_a)\) (\(k \ge 0\)) hitting the sample set \(\{X_1,\dots,X_r\}\) equals \(X_{\tau(a)}\) (allowing a complete cycle return when \(\tau(a) = a\)). Define the joint probability that \(r\) uniformly sampled labels are injective, all lie on cycles longer than \(L^2\), and induce successor permutation \(\tau\):
\begin{equation}\label{eq:next-law}
  \nu_{L,v,g}(\tau)
  := \frac{1}{N^r}\,\E\!\Bigl[\#\bigl\{X : X \text{ injective},\; \forall a,\; \abs{\cC(\pi, X_a)} > L^2,\; X \text{ induces } \tau\bigr\}\Bigr]
\end{equation}
(with \(\nu_{0,v,g}(\tau) := 0\) when \(L = 0\) and \(r \ge 1\), and \(\nu_{L,v,g}(\tau) = 1\) for \(r = 0\)). Notice that \(\sum_{\tau \in S_r} \nu_{L,v,g}(\tau) \le 1\) measures the total acceptance probability of the injective all-long event, so conditional on acceptance, Theorem~\ref{thm:successor} below states that the limiting successor permutation is uniform on \(S_r\).

For the limiting Poisson--Dirichlet distribution~\cite{Kingman1975}, let \(U = (U_0, U_1, \dots)\) be an infinite sequence of independent uniform random variables on \([0,1]\) with product Lebesgue measure \(\mathbb{P}_{\mathrm{stick}}\), define the stick-breaking pieces
\begin{equation}\label{eq:sticks}
  \xi_j(U) := U_j \prod_{m=0}^{j-1} (1 - U_m) \qquad (j \in \Nat),
\end{equation}
and let \(X(U) = (X_0(U), X_1(U), \dots)\) denote the positive pieces \(\xi_j(U)\) ranked in nonincreasing order (breaking ties by smaller index) and padded by zeros whenever only finitely many pieces are positive (such as when \(U_0 = 1\) or \(U = 0\)). Similarly, for any finite permutation \(\pi \in S_N\), let \(R(\pi) = (R_0(\pi), R_1(\pi), \dots)\) be the nonincreasing sequence of normalized cycle lengths \(\abs{\cC}/N\) padded by zeros (with \(R(\pi) := 0\) at \(L = 0\)). Because every nonincreasing nonnegative sequence with sum at most \(1\) obeys \(x_i \le (i + 1)^{-1}\), both \(R(\pi)\) and \(\theta\,X(U)\) lie in \(\ell^p(\Nat)\) for every real exponent \(p > 1\).

\begin{theorem}[Finite-sample successor law]\label{thm:successor}
There exist universal constants \(\sigma \ge 2048\) and \(G \ge 10^{19}\) such that for every \(v > 0\) and \(g \ge G\) with \(2v/g \ge \sigma\), setting \(\theta := \theta_-(v,g) = \theta_+(v,g) \in [31/32, 1)\), every integer \(r \ge 0\) and every permutation \(\tau \in S_r\) satisfy
\begin{equation}\label{eq:successor-limit}
  \lim_{L\to\infty} \nu_{L,v,g}(\tau) = \frac{\theta^r}{r!}.
\end{equation}
\end{theorem}

\begin{theorem}[Weak convergence in \(\ell^p\) to \(\theta\,\PD(1)\)]\label{thm:ranked}
For every \(L \ge 1\) and \(\pi \in S_N\), \(R(\pi)\) is nonincreasing, nonnegative, and satisfies \(\sum_{i=0}^{\infty} R_i(\pi) = 1\); for \(\mathbb{P}_{\mathrm{stick}}\)-almost every \(U\), \(\sum_{i=0}^{\infty} X_i(U) = 1\). Moreover, there exist universal constants \(\sigma \ge 2048\) and \(G \ge 10^{19}\) such that for every \(v > 0\) and \(g \ge G\) with \(2v/g \ge \sigma\), setting \(\theta := \theta_-(v,g) = \theta_+(v,g) \in [31/32, 1)\), for every real exponent \(p > 1\):
\begin{enumerate}
  \item \(R(\pi) \in \ell^p\) for every \(L \in \Nat, \pi \in S_N\), and \(\theta\,X(U) \in \ell^p\) for every \(U \in [0,1]^{\Nat}\).
  \item For every continuous function \(\varphi : \ell^p \to \R\), the composition \(U \mapsto \varphi(\theta\,X(U))\) is \(\mathbb{P}_{\mathrm{stick}}\)-integrable and
  \begin{equation}\label{eq:ranked-limit}
    \lim_{L\to\infty} \E\bigl[\varphi(R(\pi))\bigr]
    = \int \varphi\bigl(\theta\,X(U)\bigr)\,\dd\mathbb{P}_{\mathrm{stick}}(U).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniform cycle-length law and logarithmic counts]\label{thm:cycle-law}
There exist universal constants \(\sigma \ge 2048\) and \(G \ge 10^{19}\) such that for every \(v > 0\) and \(g \ge G\) with \(2v/g \ge \sigma\), setting \(\theta := \theta_-(v,g) = \theta_+(v,g) \in [31/32, 1)\):
\begin{enumerate}
  \item \emph{Size-biased weak limit.} For every continuous \(\varphi : \R \to \R\),
  \begin{equation}\label{eq:size-biased}
    \lim_{L\to\infty} \E\!\Biggl[\sum_{\cC} \frac{\abs{\cC}}{L^3}\,\varphi\!\biggl(\frac{\abs{\cC}}{L^3}\biggr)\Biggr]
    = (1 - \theta)\,\varphi(0) + \int_{0}^{\theta} \varphi(x)\,\dd x.
  \end{equation}
  \item \emph{Uniform tail profile.} For every \(\varepsilon > 0\), there exists \(M \in \Nat\) such that for all \(L \ge M\) and \(k \ge M\),
  \begin{equation}\label{eq:uniform-tail}
    \biggl\lvert T_{k,L}(v,g) - \max\biggl(\theta - \frac{k}{L^3},\; 0\biggr)\biggr\rvert < \varepsilon.
  \end{equation}
  \item \emph{Arbitrary subvolume moving cutoffs.} For every sequence \(k_L \to \infty\) with \(k_L / L^3 \to 0\),
  \begin{equation}\label{eq:all-subvol}
    \lim_{L\to\infty} T_{k_L, L}(v,g) = \theta,
    \qquad
    \lim_{L\to\infty} \E\Bigl[\abs{F_{k_L}(\pi) - \theta}^p\Bigr] = 0
    \qquad (\forall p > 0).
  \end{equation}
  \item \emph{Expected cycle counts.} Letting \(\cC(\pi)\) denote the set of cycles of \(\pi\), for every \(0 < a \le b \le \theta\),
  \begin{equation}\label{eq:log-counts}
    \lim_{L\to\infty} \E\!\Bigl[\#\bigl\{\cC \in \cC(\pi) : a L^3 < \abs{\cC} \le b L^3\bigr\}\Bigr]
    = \log\frac{b}{a}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
To prove Theorem~\ref{thm:successor}, we extend the parcel-comparison estimate of Theorem~\ref{thm:pair-limit} to all contiguous cycle segments (where endpoint color differences contribute at most \(2\)) and, for an auxiliary positive integer \(d \in \Nat_{>0}\), truncate segments between consecutive marks at length \(n = \lfloor V/d \rfloor + 1\). Swapping endpoints belonging to two distinct segments exchanges their destinations using the orthogonality of complementary first-visit indicator changes; holding \(d\) fixed while sending \(L \to \infty\), controlling the auxiliary contact errors at that \(d\) (which leaves a truncation remainder of order \(r^2/d\)) and calibrating against the exact pair limit \(\E[F_{L^2}^2] - 2 P_{2,L} \to 0\), and finally sending \(d \to \infty\) shows that all \(r!\) injective all-long successor events become asymptotically equiprobable with combined mass \(\theta^r\), each having limiting probability \(\theta^r/r!\).

For Theorem~\ref{thm:ranked}, grouping \(r\) marks into blocks of sizes \(d_1,\dots,d_m \ge 2\) and reading intra-block cycle coincidences from \(\tau\) (up to collision and short-separation error bounded by \(r^2 (L^2 + 1) / V\)) shows that every finite mixed power-sum moment \(\E[\prod_{q=1}^{m} \sum_{\cC} (\abs{\cC}/V)^{d_q}]\) converges to the corresponding moment of \(\theta\,X(U)\). Because the set of nonincreasing nonnegative sequences of sum \(\le 1\) is compact in the product topology and uniformly dominated by \((i+1)^{-1}\) in \(\ell^p\) for every \(p > 1\), the embedding into \(\ell^p\) is continuous, every continuous \(\varphi : \ell^p \to \R\) is bounded and uniformly approximable by polynomials in power sums on this compact simplex, and~\eqref{eq:ranked-limit} follows. Note that \(\ell^1\) convergence fails because \(\sum_i R_i(\pi) = 1\) at every finite \(L \ge 1\) whereas \(\sum_i \theta\,X_i(U) = \theta < 1\) almost surely. Finally, using single-block moments of every size \(k + 1 \ge 2\) together with total mass one yields the size-biased weak limit~\eqref{eq:size-biased} with atom \(1 - \theta\) at \(0\) and uniform density \(1\) on \((0, \theta)\); testing against smoothed indicators together with the fixed-cutoff limits of Theorem~\ref{thm:ordinary-mass} rules out leakage from the atom at \(0\), giving~\eqref{eq:uniform-tail}, \eqref{eq:all-subvol}, and dividing by \(x\) on \([a, b]\) gives~\eqref{eq:log-counts}.
\end{proof}

%% file: winding.tex
\section{Individual-Cycle Winding and Counterflow Cancellation}\label{sec:winding}

In the ideal Bose gas at \(g = 0\), distinct cycles have uncorrelated windings, so \(J_L = 0\) and \(I_L = W_{2,L} = v L Y_L\) (Theorem~\ref{thm:ideal}). At the opposite extreme of nearest-neighbor random interchange, every transposition displaces two labels in opposite directions so that \(W_i = 0\) deterministically on every history, and at sufficiently large fixed times on three-dimensional tori the rescaled windings of the largest cycles converge jointly to increments of a single Brownian bridge~\cite{MisakiInterchange}.

In the soft-core Bose--Hubbard model throughout the intermediate normal exchange interval \([G, 2v/\sigma]\), nonzero net winding remains possible at finite \(L\), yet the total winding second moment (variance, since \(\E[W_i] = 0\) by reflection symmetry) \(W_{2,L} = I_L + J_L\) decays exponentially in \(L\) while individual macroscopic cycles continue to wind globally around the torus. In this section we resolve the full second-moment winding structure: linear lower bounds, exact-cancellation events, finite-volume current bounds, exact growth exponents \(1\) and \(2\), removal of logarithmic factors, exact isotropic limits \(I_L/L \to \kappa\) and \(J_L/L \to -\kappa\) along all integer tori and all three axes, and the uniform macroscopic winding-length profile \(\kappa\max(1 - \rho/\theta, 0)^2\) (leaving the full joint distribution of individual cycle windings open).

\subsection{Linear lower bounds and exact counterflow cancellation}\label{subsec:wind-lower}

For a parameter \(d > 0\) (so \(L/d\) represents the minimum number of particles per full torus turn) and axis \(i \in \{1,2,3\}\), call a history \(h = (\pi, x, w)\) \emph{\(d\)-balanced} along axis \(i\) (written \(h \in \mathcal{B}_{d,i}\)) if
\begin{equation}\label{eq:balanced-def}
  W_i(w) = 0,
  \quad
  \forall \cC,\; L\abs{W_{\cC,i}(w)} \le d\,\abs{\cC},
  \quad
  (\exists\,\cC,\; W_{\cC,i}(w) > 0),
  \quad
  (\exists\,\cD,\; W_{\cD,i}(w) < 0).
\end{equation}
Define the unconditioned balanced probability, balanced self-winding expectation, and short-cycle winding contribution:
\begin{equation}\label{eq:balanced-obs}
\begin{aligned}
  p_{\mathrm{bal}}(v,g,d,i,L) &:= \E\bigl[\ind{h \in \mathcal{B}_{d,i}}\bigr], &
  I_{\mathrm{bal}}(v,g,d,i,L) &:= \E\biggl[\ind{h \in \mathcal{B}_{d,i}}\sum_{\cC} W_{\cC,i}^2\biggr], \\
  I_L^{(< L/d)}(v,g,i) &:= \E\biggl[\sum_{\cC : d\abs{\cC} < L} W_{\cC,i}^2\biggr]. & &
\end{aligned}
\end{equation}
Similarly, for relative length threshold \(\rho \ge 0\) and squared-winding threshold \(q \ge 0\), call a cycle \(\cC\) \emph{\((\rho, q)\)-selected} along axis \(i\) if \(\abs{\cC} \ge \rho L^3\) and \(W_{\cC,i}^2 \ge q\), and define
\begin{equation}\label{eq:macro-obs}
\begin{aligned}
  I_L^{(\ge \rho)}(v,g,i) &:= \E\biggl[\sum_{\abs{\cC} \ge \rho L^3} W_{\cC,i}^2\biggr], \\
  I_{\mathrm{mac}}(v,g,d,\rho,q,i,L) &:= \E\biggl[\ind{h \in \mathcal{B}_{d,i}}
    \sum_{\substack{\abs{\cC} \ge \rho L^3 \\ W_{\cC,i}^2 \ge q}} W_{\cC,i}^2\biggr], \\
  p_{\mathrm{mac}}(v,g,d,\rho,q,i,L) &:= \E\Bigl[\ind{h \in \mathcal{B}_{d,i},\;
    \exists\,\cC : \abs{\cC} \ge \rho L^3 \text{ and } W_{\cC,i}^2 \ge q}\Bigr].
\end{aligned}
\end{equation}

\begin{theorem}[Individual-cycle winding and exact counterflow concentration]\label{thm:wind-lower}
Individual-cycle winding and neutral counterflow satisfy the following bounds:
\begin{enumerate}
  \item \emph{All-parameter short-cycle suppression.} For every \(v > 0\) and \(g \ge 0\), setting \(d := 2vg + 6v\ee^3 > 0\), for all sufficiently large \(L\) and all axes \(i\),
  \begin{equation}\label{eq:short-winding}
    0 \le I_L^{(< L/d)}(v,g,i) \le \ee^{-L/2},
    \qquad
    I_L(v,g,i) \le (d L^2)^2 + \ee^{-L/2}.
  \end{equation}
  \item \emph{Linear lower bound and exponential total suppression.} There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(p, c, A > 0\) such that for every \(v > 0\) and \(g \ge G\) with \(s = 2v/g \ge \sigma\), we have \(P_- \ge p\), \(\theta_\pm \ge 31/32\), \(g \in \cN_v^{(i)}\), \(Y_L \to 0\), \(J_L/I_L \to -1\), and for all sufficiently large \(L\), \(P_{2,L} \ge p\), \(T_{L^2,L} \ge 31/32\), and along every axis \(i\),
  \begin{equation}\label{eq:ind-wind}
    \frac{I_L}{L} \ge c s,
    \qquad
    \frac{J_L}{L} \le -c s,
    \qquad
    \frac{I_L - J_L}{v L} \ge \frac{4c}{g},
    \qquad
    0 \le W_{2,L} \le A\,\ee^{-L}.
  \end{equation}
  \item \emph{Concentration on balanced opposite-winding histories.} There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(c > 0\) (in particular, one may take the same wedge after halving the constant \(c\) of part~(2)) such that for every \(v > 0\) and \(g \ge G\) with \(s = 2v/g \ge \sigma\), setting \(d = 2vg + 6v\ee^3\), for all sufficiently large \(L\) and every axis \(i\),
  \begin{equation}\label{eq:opp-wind}
    \frac{I_{\mathrm{bal}}(v,g,d,i,L)}{L} \ge c s,
    \qquad
    p_{\mathrm{bal}}(v,g,d,i,L) \ge \frac{c s}{d^2 L^3},
    \qquad
    0 \le I_L - I_{\mathrm{bal}} \le \ee^{-L/2}.
  \end{equation}
  \item \emph{Macroscopic same-cycle winding events.} There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(c, \rho > 0\) such that for every \(v > 0, g \ge G\) with \(s = 2v/g \ge \sigma\), setting \(d = 2vg + 6v\ee^3\) and \(q = c \rho s L\), for all sufficiently large \(L\) and all axes \(i\),
  \begin{equation}\label{eq:macro-wind}
    \frac{I_L^{(\ge \rho)}}{L} \ge 3 c s,
    \qquad
    \frac{I_{\mathrm{mac}}(v,g,d,\rho,q,i,L)}{L} \ge c s,
    \qquad
    p_{\mathrm{mac}}(v,g,d,\rho,q,i,L) \ge \frac{c s}{d^2 L^3}.
  \end{equation}
  Moreover, there exists \(S \ge 2048\) such that for every \(B \ge S\), there exist \(v_0(B) \ge 2^{45}\) and \(\rho, c, p > 0\) (with \(2v/B \ge 10^{19}\) for \(v \ge v_0(B)\)) such that for all sufficiently large \(L\), simultaneously for all \(v \ge v_0(B)\) and all \(g \in [2v/B, 2v/S]\), for each axis \(i \in \{1,2,3\}\) separately (with the same \(p > 0\)), the balanced macroscopic \(\sqrt{s L}\)-winding event has \emph{volume-independent} positive probability:
  \begin{equation}\label{eq:wind-prob}
    p_{\mathrm{mac}}\bigl(v,g,d,\rho, c(2v/g)L, i, L\bigr) \ge p > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For~\eqref{eq:short-winding}, tilting only the real hops of the cycle containing a fixed label gives the unconditional exponential hop bound \(\E[\ee^{3 H_{\cC}} \ind{\abs{\cC} = m}] \le \ee^{d m}\) with \(d = 2vg + 6v\ee^3\); since \(L\abs{W_{\cC,i}} \le H_{\cC}\), cycles violating \(L\abs{W_{\cC,i}} \le d\abs{\cC}\) (and in particular all winding cycles of length \(< L/d\)) contribute at most \(\ee^{-L/2}\) to \(I_L\). For~\eqref{eq:ind-wind}, partitioning the exchange period \(s\) into \(k \ge s/(2\sigma)\) equal strips and assembling a trial current across all strips without assuming independence allocates a positive discrete-Stokes energy \(\Omega(L)\) to each strip while charging each contact only once, giving \(I_L \ge c s L\) alongside the exponential bound \(W_{2,L} \le A\ee^{-L}\) and hence~\eqref{eq:opp-wind}. Combining strip trial coefficients on the same macroscopic cycle gives~\eqref{eq:macro-wind}, while covering any compact exchange band \([S, B]\) by finitely many dyadic intervals directly constructs a dyadic-band probability lower bound and subtracts the exceptional unbalanced contribution to yield the volume-independent constant \(p > 0\) in~\eqref{eq:wind-prob}.
\end{proof}

\subsection{Current bounds and exact growth exponents}\label{subsec:wind-exponents}

Moving from lower bounds to sharp upper bounds on \(I_L\) and \(I_{2,L}\) requires unconditional control of microscopic particle hops and integrated currents. Let \(H_j(w)\) denote the number of real hops taken by particle label \(j\) in a word \(w\).

\begin{proposition}[Single-leg hop moment and antisymmetric current bounds]\label{prop:current}
The microscopic path measure obeys the following hop and current estimates:
\begin{enumerate}
  \item \emph{Single-particle exponential hop moment.} For every \(L \in \Nat\), every \(v, g \ge 0\), and every particle label \(j\),
  \begin{equation}\label{eq:leg-moment}
    \E\bigl[\ee^{3 H_j(w)}\bigr] \le 2\,\exp\bigl(2vg + 6v\ee^3\bigr),
  \end{equation}
  uniform in the box size \(L\) (averaging unconditionally over all cycle lengths).
  \item \emph{All-parameter quadratic current bound.} For every \(L \ge 1\), every \(v, g \ge 0\), and every label-dependent event weight \(q\) satisfying \(q(\varnothing) = 0\) and edge antisymmetry \(q((x,i,-), j) = -q((x,i,+), j)\),
  \begin{equation}\label{eq:current-bound}
    \E\biggl[\biggl(\sum_{a=1}^{n} q(w_a)\biggr)^{\!2}\biggr]
    \le \frac{v}{L^3}\sum_{e}\sum_{j=1}^{L^3} q(e, j)^2,
  \end{equation}
  counting both edge orientations in the sum over \(e\). Moreover, for any subgroup \(H_0 \le S_N\), restricting via the indicator \(\ind{\pi \in H_0}\) satisfies \(\E[\ind{\pi \in H_0}(\sum_{a=1}^{n} q(w_a))^2] \le \Prob_{L,v,g}(H_0)\,\frac{v}{L^3}\sum_e\sum_{j=1}^{L^3} q(e, j)^2\).
  \item \emph{Strong-coupling current Laplace bound.} For every \(v \ge 1\) and \(g \ge 10^{19}\), there exists \(C = C(v,g) > 0\) such that for all sufficiently large \(L\) and every edge-antisymmetric weight \(z\) (\(z(x,i,-) = -z(x,i,+)\)) obeying \(v \sum_e z(e)^2 \le 1\), extending \(z\) to events by \(z(\varnothing) := 0\) and \(z(e, j) := z(e)\),
  \begin{equation}\label{eq:current-laplace}
    \E\biggl[\exp\biggl(\sum_{a=1}^{n} z(w_a)\biggr)\biggr]
    \le \exp\biggl(C\,v\sum_{e} z(e)^2\biggr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{theorem}[Exact winding growth exponents and macroscopic localization]\label{thm:exponents}
There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(c > 0\) such that for every \(v > 0\) and \(g \ge G\) with \(s = 2v/g \ge \sigma\):
\begin{enumerate}
  \item \emph{Subballistic winding.} Along every axis \(i\), \(I_L/L \ge c s\) eventually, while \(\lim_{L\to\infty} I_L/L^4 = 0\) and \(\lim_{L\to\infty} J_L/L^4 = 0\).
  \item \emph{Exact first-moment growth exponent \(1\).} There exists an integer \(a = a(v,g) \in \Nat\) such that for all sufficiently large \(L\) and every axis \(i\),
  \begin{equation}\label{eq:exp-one}
    c s \le \frac{-J_L}{L} \le \frac{I_L}{L} \le \bigl(\lfloor \log_2 L \rfloor\bigr)^a,
  \end{equation}
  so \(\lim_{L\to\infty} (\log I_L / \log L) = \lim_{L\to\infty} (\log(-J_L) / \log L) = 1\), and \(\lim_{L\to\infty} I_L / L^{1+\delta} = \lim_{L\to\infty} J_L / L^{1+\delta} = 0\) for every \(\delta > 0\).
  \item \emph{Exact second-moment growth exponent \(2\).} There exists \(a = a(v,g) \in \Nat\) such that for all sufficiently large \(L\) and every axis \(i\),
  \begin{equation}\label{eq:exp-two}
    (c s L)^2 \le I_L^2 \le I_{2,L} \le L^2 \bigl(\lfloor \log_2 L \rfloor\bigr)^a,
    \qquad
    \lim_{L\to\infty}\frac{\log I_{2,L}}{\log L} = 2.
  \end{equation}
  \item \emph{Localization to macroscopic cycles.} There exists \(a = a(v,g) \in \Nat\) such that for all sufficiently large \(L\), every \(\rho \ge 0\), and every axis \(i\),
  \begin{equation}\label{eq:wind-loc}
    0 \le \frac{I_L - I_L^{(\ge \rho)}}{L}
    \le \bigl(\lfloor \log_2 L \rfloor\bigr)^a \bigl(L^{-1/2} + \rho\bigr).
  \end{equation}
  In particular, for any eventually nonnegative sequence \(\rho_L\) satisfying \((\lfloor \log_2 L \rfloor)^a \rho_L \to 0\) (for example \(\rho_L = (L^2 + 1)/L^3\), isolating cycles of length strictly greater than \(L^2\), or \(\rho_L = 2/L\), isolating cycles of length at least \(2L^2\)), \((I_L - I_L^{(\ge \rho_L)})/L \to 0\) and \(I_L^{(\ge \rho_L)} / I_L \to 1\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Proposition~\ref{prop:current}, detaching a single label from symmetrization gives~\eqref{eq:leg-moment}. For~\eqref{eq:current-bound}, block-triangular matrix exponentials decompose the integrated current squared into unequal-time insertions of real antisymmetric matrices (which are nonpositive under the projected trace) plus an equal-time term bounded directly by the uniform single-label distribution and Gram representation of the heat kernel. For each Fourier wavevector \(k \in \Lambda_L\), define the hop-only unnormalized Fourier current \(\widehat{J}_i(k) := \sum_{a : w_a = (e_a, j_a)} \epsilon_i(e_a)\,\ee^{2\pi\ii k \cdot x_a/L}\), where \(e_a = (x_a, i_a, s_a)\) has base site \(x_a\). Applying the real quadratic bound~\eqref{eq:current-bound} separately to the cosine and sine parts of \(\widehat{J}_i(k)\) and summing gives \(\E[\abs{\widehat{J}_i(k)}^2] \le 2 v V\), which combines with the low-frequency Green-mass bound to yield the all-parameter estimate \(\E[V^{-1}\sum_{R^2\delta(k)\le 1} \abs{\widehat{J}_i(k)}^2/\delta(k)] \le 16004\,v V/R\) for all \(v, g \ge 0\), \(L \ge 1\), and \(0 < R \le L\), where \(\delta(k) := L^{-2} + 2\sum_{j=1}^{3}(1 - \cos(2\pi k_j/L))\), alongside discrete divergence and real Nash inequalities (the latter for \(0 < 2R \le L\)). Separately, for~\eqref{eq:current-laplace}, a projected real Golden--Thompson inequality~\cite{Golden1965,Thompson1965} proved by dyadic subdivision, combined with uniform exponential occupation moments at strong coupling, controls the exponential current moment locally near \(z = 0\) and powers all higher moments of the negative-Sobolev current energy.

In Theorem~\ref{thm:exponents}, reconstructing single-particle displacements up to cutoff \(R\) using~\eqref{eq:leg-moment} and a signed exchange identity, together with convergence of the truncated signed bias, the exact pair limit \(P_{2,L} \to \theta^2/2\), moving-cutoff mass convergence, and exponential suppression of the total winding, gives \(I_L/L^4 \to 0\) after removing the displacement cutoff \(R\). To sharpen this to~\eqref{eq:exp-one}, we eliminate waiting steps, mark independent random sites on the resulting circuits, establish a finite-switch energy identity linking marked-arc squared displacements to total current response, absorb low-frequency current energy via the Green-energy estimates, and bound local comparison failures across all sites simultaneously (which leaves the logarithmic factor \((\lfloor \log_2 L \rfloor)^a\)). Squaring the marked-arc displacement sum and constructing two-site bypass paths yields~\eqref{eq:exp-two}, while tuning the auxiliary mark density so short cycles evade marking with probability at least \(1/2\) under the compressed-circuit size control and mark-density condition (treating exceptional histories separately) yields~\eqref{eq:wind-loc}.
\end{proof}

\subsection{Linear upper bound and the isotropic winding limit}\label{subsec:wind-limit}

Removing the logarithmic factor from~\eqref{eq:exp-one} and proving genuine convergence of \(I_L/L\) along all integers \(L \to \infty\) require two further ideas: triple-averaged dyadic flux duality (yielding a finite \(L\)-independent upper bound) and direct finite-box comparison of truncated conditional adjoint gradients (proving the Cauchy property without postulating an infinite-volume corrector).

\begin{theorem}[Linear upper bound and exact isotropic winding limit]\label{thm:winding-limit}
Along the strong-exchange wedge, the normalized winding moments admit linear upper bounds and exact isotropic limits:
\begin{enumerate}
  \item \emph{Removal of logarithmic factors.} There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(c > 0\) such that for every \(v > 0\) and \(g \ge G\) with \(s = 2v/g \ge \sigma\), there exists \(A_1 = A_1(v,g) > 0\) such that for all sufficiently large \(L\) and every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:wind-linear}
    c s \le \frac{-J_L(v,g,i)}{L} \le \frac{I_L(v,g,i)}{L} \le A_1(v,g).
  \end{equation}
  \item \emph{Isotropic thermodynamic winding limit.} There exist universal constants \(\sigma \ge 2048\), \(G \ge 10^{19}\), and \(c, A > 0\) such that for every \(v > 0\) and \(g \ge G\) with \(s = 2v/g \ge \sigma\), there exists a finite strictly positive coefficient \(\kappa = \kappa(v,g) > 0\) (common to all three coordinate axes) satisfying
  \begin{equation}\label{eq:kappa-lower}
    \kappa \ge c\,\frac{2v}{g},
    \qquad
    \frac{2\kappa}{v} \ge \frac{4c}{g},
  \end{equation}
  such that for all sufficiently large \(L\) and all axes \(i\), \(0 \le W_{2,L}(v,g,i) \le A\,\ee^{-L}\), and along all integers \(L \to \infty\) and every axis \(i \in \{1,2,3\}\),
  \begin{equation}\label{eq:wind-limit}
  \begin{aligned}
    \lim_{L\to\infty}\frac{I_L(v,g,i)}{L} &= \kappa, &
    \lim_{L\to\infty}\frac{J_L(v,g,i)}{L} &= -\kappa, \\
    \lim_{L\to\infty}\frac{I_L(v,g,i) - J_L(v,g,i)}{v L} &= \frac{2\kappa}{v}, &
    \lim_{L\to\infty} Y_L(v,g,i) &= 0.
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Macroscopic winding-length profile]\label{thm:winding-profile}
On a temperature-independent wedge \(v > 0\), \(g \ge G \ge 10^{19}\), \(2v/g \ge \sigma \ge 2048\), at every fixed \((v, g)\) the coefficient \(\kappa = \kappa(v,g) \ge c(2v/g) > 0\) of Theorem~\ref{thm:winding-limit} and the infinite-cycle mass \(\theta = \theta_-(v,g) \in [31/32, 1)\) jointly determine the length distribution of squared winding along every axis \(i \in \{1,2,3\}\):
\begin{enumerate}
  \item For every continuous function \(\varphi : \R \to \R\),
  \begin{equation}\label{eq:profile-weak}
    \lim_{L\to\infty}\frac{1}{L}\,\E\!\Biggl[\sum_{\cC} W_{\cC,i}^2\,\varphi\!\biggl(\frac{\abs{\cC}}{L^3}\biggr)\Biggr]
    = 2\kappa \int_{0}^{1} (1 - x)\,\varphi(\theta x)\,\dd x.
  \end{equation}
  \item For every \(\varepsilon > 0\), for all sufficiently large integers \(L\), simultaneously for all \(\rho \in [0, 1]\),
  \begin{equation}\label{eq:profile-uniform}
    \biggl\lvert \frac{I_L^{(\ge \rho)}(v,g,i)}{L}
      - \kappa\,\max\!\biggl(1 - \frac{\rho}{\theta},\; 0\biggr)^{\!2}\biggr\rvert < \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

Figure~\ref{fig:profiles} displays the exact limiting cycle-mass tail~\eqref{eq:uniform-tail} (evaluated at cutoff \(\max\{L^2, \lfloor \rho V\rfloor\}\) so that convergence is uniform on the entire closed interval \(\rho \in [0, 1]\)) alongside the exact macroscopic winding-length profile~\eqref{eq:profile-uniform}, and contrasts the winding cancellation structure at \(g = 0\) and inside \([G, 2v/\sigma]\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.75,5.45);

  \fill[sfbluefill!75]
    (1.15,0.95) --
    plot[domain=0:1,samples=60] ({1.15 + 5.73913*\x}, {0.95 + 4.28571*(1-\x)*(1-\x)}) --
    (6.88913,0.95) -- cycle;

  \draw[midgray!70,densely dotted,line width=0.65pt] (4.0196,0.95) -- (4.0196,3.0929);
  \draw[midgray!70,densely dotted,line width=0.65pt] (1.15,3.0929) -- (4.0196,3.0929);
  \draw[midgray!70,densely dotted,line width=0.65pt] (1.15,2.0214) -- (4.0196,2.0214);

  \draw[midgray!60,densely dotted,line width=0.65pt] (6.8891,0.95) -- (6.8891,5.45);

  \draw[examber,densely dashed,line width=1.4pt]
    (1.15,5.2357) -- (6.8891,0.95) -- (7.75,0.95);

  \draw[sfblue,line width=1.5pt]
    plot[domain=0:1,samples=80] ({1.15 + 5.73913*\x}, {0.95 + 4.28571*(1-\x)*(1-\x)})
    -- (7.75,0.95);

  \fill[sfblue] (1.15,5.2357) circle (2.0pt);
  \fill[sfblue] (4.0196,2.0214) circle (2.0pt);
  \draw[examber,fill=white,line width=0.9pt] (4.0196,3.0929) circle (2.0pt);
  \fill[sfblue] (6.8891,0.95) circle (1.9pt);

  \node[anchor=south west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=examber,inner sep=1pt]
    at (4.10,3.12) {\((\tfrac{1}{2}, \tfrac{1}{2})\)};
  \node[anchor=south west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=sfblue,inner sep=1pt]
    at (4.10,2.06) {\((\tfrac{1}{2}, \tfrac{1}{4})\)};

  \draw[examber,densely dashed,line width=1.4pt] (2.46,4.96) -- (2.92,4.96);
  \draw[examber,fill=white,line width=0.85pt] (2.69,4.96) circle (1.6pt);
  \node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt]
    at (3.00,4.96) {\(T_{\max\{L^2,\lfloor \rho V\rfloor\}, L}/\theta \to (1 - \rho/\theta)_+\)};

  \draw[sfblue,line width=1.5pt] (2.46,4.50) -- (2.92,4.50);
  \fill[sfblue] (2.69,4.50) circle (1.6pt);
  \node[anchor=west,font=\fontsize{5.9pt}{6.8pt}\selectfont,inner sep=0pt]
    at (3.00,4.50) {\(I_L^{(\ge\rho)}/(\kappa L) \to (1 - \rho/\theta)_+^2\)};

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.38,5.38) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.75,5.45);
\foreach \u in {0, 0.25, 0.5, 0.75, 1.0} {
  \pgfmathsetmacro{\tx}{1.15 + 5.73913*\u}
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.45) -- (\tx,5.33);
}
\foreach \u in {0.125, 0.375, 0.625, 0.875, 1.125} {
  \pgfmathsetmacro{\tx}{1.15 + 5.73913*\u}
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.45) -- (\tx,5.38);
}
\foreach \z in {0, 0.25, 0.5, 0.75, 1.0} {
  \pgfmathsetmacro{\ty}{0.95 + 4.28571*\z}
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (7.75,\ty) -- (7.63,\ty);
}
\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (2.5848,0.95) {\(0.25\)};
\node[below=2pt,font=\scriptsize] at (4.0196,0.95) {\(0.5\)};
\node[below=2pt,font=\scriptsize] at (5.4543,0.95) {\(0.75\)};
\node[below=2pt,font=\scriptsize] at (6.8891,0.95) {\(1\)};
\node[font=\footnotesize] at (4.45,0.14) {Normalized cycle-length cutoff \(\rho / \theta\)};

\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.15,2.0214) {\(0.25\)};
\node[left=2pt,font=\scriptsize] at (1.15,3.0929) {\(0.5\)};
\node[left=2pt,font=\scriptsize] at (1.15,4.1643) {\(0.75\)};
\node[left=2pt,font=\scriptsize] at (1.15,5.2357) {\(1\)};
\node[rotate=90,font=\footnotesize] at (0.14,3.20) {Normalized limiting fraction};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.42,5.44) {(b)};

\draw[black,line width=0.65pt] (9.22,3.25) -- (14.88,3.25);
\node[left=2pt,font=\scriptsize] at (9.22,3.25) {\(0\)};
\draw[black,->,line width=0.55pt] (9.22,1.68) -- (9.22,4.96);
\node[rotate=90,font=\footnotesize] at (8.66,3.15) {Winding per side \(L\)};

\fill[sfbluefill] (9.68,3.25) rectangle (10.22,4.68);
\draw[sfblue,line width=0.9pt] (9.68,3.25) rectangle (10.22,4.68);
\node[above=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=sfblue] at (9.95,4.68) {\(I_L/L\)};

\draw[locred,fill=white,line width=0.9pt] (10.65,3.25) circle (2.2pt);
\node[below=4pt,font=\fontsize{6.1pt}{6.9pt}\selectfont,text=locred] at (10.65,3.25) {\(J_L/L = 0\)};

\fill[sfblue!30] (11.06,3.25) rectangle (11.60,4.68);
\draw[sfblue,densely dashed,line width=0.9pt] (11.06,3.25) rectangle (11.60,4.68);
\node[above=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=sfblue] at (11.33,4.68) {\(v Y_L\)};

\node[font=\fontsize{6.5pt}{7.5pt}\selectfont\bfseries,text=sfblue,align=center]
  at (10.65,1.38) {Ideal endpoint\\[-0.5pt]\(g = 0\)};
\node[font=\fontsize{6.0pt}{6.9pt}\selectfont,text=subgray,align=center]
  at (10.56,0.88) {\(I_L/L = v Y_L \to 2v\theta_0\)};

\draw[midgray!45,densely dotted,line width=0.65pt] (12.06,0.92) -- (12.06,4.92);

\fill[examberfill] (12.44,3.25) rectangle (12.98,4.38);
\draw[examber,line width=0.9pt] (12.44,3.25) rectangle (12.98,4.38);
\node[above=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=examber] at (12.71,4.38) {\(+\kappa\)};

\fill[locredfill] (13.16,3.25) rectangle (13.70,2.12);
\draw[locred,densely dashed,line width=0.9pt] (13.16,3.25) rectangle (13.70,2.12);
\node[below=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=locred] at (13.43,2.12) {\(-\kappa\)};

\fill[black] (14.22,3.25) circle (2.1pt);
\node[above=4pt,font=\fontsize{5.6pt}{6.5pt}\selectfont,align=center]
  at (14.22,3.30) {\((I_L+J_L)/L\)\\[-0.5pt]\(\to 0\)};

\draw[subgray,<->,line width=0.7pt] (14.98,2.14) -- (14.98,4.36);
\node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray,inner sep=1.5pt]
  at (15.04,3.70) {\(2\kappa\)};

\node[font=\fontsize{6.5pt}{7.5pt}\selectfont\bfseries,text=examber,align=center]
  at (13.52,1.38) {Normal exchange\\[-0.5pt]\(G \le g \le 2v/\sigma\)};
\node[font=\fontsize{6.0pt}{6.9pt}\selectfont,text=subgray,align=center]
  at (13.58,0.88) {\((I_L - J_L)/(v L) \to 2\kappa/v\)};
\node[font=\footnotesize] at (12.05,0.14) {Regime comparison along fixed-\(v\) isotherm};
\end{tikzpicture}
\caption{Exact quantitative cycle-length and winding profiles in the normal exchange-cycle regime.
\textbf{(a)} Exact limiting curves on the strong-exchange wedge \(g \ge G\), \(2v/g \ge \sigma\) as functions of the normalized cutoff \(\rho/\theta\) (writing \(x_+ := \max(x, 0)\)): the macroscopic cycle-length tail \(T_{\max\{L^2, \lfloor\rho V\rfloor\}, L}/\theta\) converges uniformly for \(\rho \in [0, 1]\) to the linear ramp \((1 - \rho/\theta)_+\) (dashed amber, Theorem~\ref{thm:cycle-law}), while the normalized expected squared winding \(I_L^{(\ge \rho)}/(\kappa L)\) converges uniformly for \(\rho \in [0, 1]\) to the quadratic profile \((1 - \rho/\theta)_+^2\) (solid blue, Theorem~\ref{thm:winding-profile}). At \(\rho = \theta/2\), cycles of length at least \(\theta V/2\) account for half of the limiting expected macroscopic particle mass (\(1/2\)) and one quarter of the limiting expected aggregate squared winding (\(1/4\)), reflecting the triangular density \(2(1 - x)\,\dd x\) in~\eqref{eq:profile-weak}.
\textbf{(b)} Schematic contrast of the signed winding decomposition \(I_L/L + J_L/L = v Y_L\) along a single fixed-\(v\) isotherm: at the ideal endpoint \(g = 0\) (Theorem~\ref{thm:ideal}), distinct cycles are uncorrelated (\(J_L/L = 0\)) so \(I_L/L = v Y_L \to 2v\theta_0\); inside the intermediate normal exchange phase \(G \le g \le 2v/\sigma\) (Theorem~\ref{thm:winding-limit}), \(I_L/L \to \kappa \ge c(2v/g) > 0\) and \(J_L/L \to -\kappa\) cancel to exponential precision (the black marker at \(0\) indicates the limit \(\lim_{L\to\infty}(I_L + J_L)/L = 0\), with \((I_L + J_L)/L = v Y_L \le A\ee^{-L}/L\) for all sufficiently large \(L\)), leaving vanishing stiffness \(Y_L \to 0\) alongside a strictly positive exchange response \((I_L - J_L)/(v L) \to 2\kappa/v \ge 4c/g\).}
\label{fig:profiles}
\end{figure}

\begin{proof}[Proof outline for Theorems~\ref{thm:winding-limit} and~\ref{thm:winding-profile}]
To remove the logarithmic power from~\eqref{eq:exp-one} and obtain~\eqref{eq:wind-linear}, we place auxiliary independent marks on waiting-erased circuits at density \(\lfloor L^{1/2400}\rfloor / L^3\), keeping the removal cost of short isolated components and exceptional samples at most \(38/L\) per unit volume. Triple-cube spatial averaging of local currents transfers local laws to auxiliary boxes and yields negative powers of the averaging width from low-frequency estimates; combining all fixed-order moments of the spatial connectivity radius with dyadic flux duality and substituting the finite-volume adjoint update solution yields an \(L\)-independent upper bound \(I_L/L \le A_1(v,g)\) after removing the auxiliary time mesh at each fixed box.

To prove convergence of \(I_L/L\) along all integer \(L \to \infty\) without assuming an infinite-volume corrector, we compare two arbitrary large integer boxes of sides \(L\) and \(M\) directly on a common sufficiently fine time mesh and auxiliary box. Comparing both boxes on the common part of their local-record laws around a uniformly sampled spatial root (with the unmatched mass controlled separately), we measure the squared conditional mean of the truncated adjoint gradient as a function of the recording radius \(r\). Because the sum of this quantity over both boxes is monotone nondecreasing and uniformly bounded in \(r\), a finite-radius pigeonhole stopping lemma forces a radius at which the increment across an additional shell is arbitrarily small, controlling the difference between the truncated adjoint equations and hence between \(I_L/L\) and \(I_M/M\). Completeness of \(\R\) yields a finite limit \(\kappa \ge c s > 0\), and coordinate-swap invariance of the canonical history weights ensures that \(\kappa\) is identical along all three axes, proving~\eqref{eq:wind-limit}.

Finally, for Theorem~\ref{thm:winding-profile}, comparing two cycle displacements against \(e\) independent length samples on the same cycle yields the exact polynomial moments
\begin{equation}\label{eq:poly-moment}
  \lim_{L\to\infty}\frac{1}{L}\,\E\!\Biggl[\sum_{\cC} W_{\cC,i}^2\biggl(\frac{\abs{\cC}}{L^3}\biggr)^{\!e}\Biggr]
  = \frac{2\kappa\,\theta^e}{(e + 1)(e + 2)}
  = 2\kappa \int_{0}^{1} (1 - x)(\theta x)^e\,\dd x
  \qquad (e \in \Nat),
\end{equation}
after eliminating mass deviations at \(L^2\) and \(\lfloor V/\lfloor\log_2 L\rfloor\rfloor\) and showing that small-average \([0,1]\)-valued weights carry negligible energy per unit volume. Weierstrass polynomial approximation on \([0,1]\) upgrades~\eqref{eq:poly-moment} to~\eqref{eq:profile-weak}, and bracketing the indicator \(\ind{x \ge \rho}\) by continuous ramps yields the uniform convergence~\eqref{eq:profile-uniform} (in particular recovering \(I_L/L \to \kappa\) at \(\rho = 0\)).
\end{proof}

%% file: discussion.tex
\section{Physical Mechanism and Open Problems}\label{sec:discussion}

Our theorems establish that at any sufficiently low fixed positive temperature in the three-dimensional canonical Bose--Hubbard model, macroscopic Feynman permutation cycles are \emph{not} synonymous with superfluidity: sweeping only the on-site repulsion \(g = U/t\) cleanly separates the stiffness upper endpoint \(u_Y^+\) from the cycle-percolation endpoints \(u_P^{\mathrm{ord}} \le u_\theta^+\). Here we summarize the microscopic physics behind this separation, compare our rigorous bounds with numerical and experimental benchmarks, and record the principal open problems.

\subsection{Microscopic mechanism: charge freezing versus neutral superexchange}\label{subsec:disc-mech}

Why do superfluid stiffness and macroscopic permutation cycles split by a factor that diverges as \(v = \beta t \to \infty\)? At canonical unit filling \(N = V = L^3\), moving a particle away from unit occupancy creates a doublon--holon pair \((1,1) \mapsto (2,0)\) whose bare interaction cost is \(U = g t\) (a vacancy alone carries zero on-site interaction energy). Above the temperature-independent repulsion threshold \(g \ge 10^{19}\) (for any \(v \ge 1\)), Theorem~\ref{thm:strong} proves directly that the one-body density matrix \(G_L(x,y)\) decays exponentially in distance (ruling out Bose--Einstein condensation and off-diagonal long-range order~\cite{Penrose1956}) and the helicity modulus \(Y_L\) decays exponentially in \(L\), with \((v,g)\)-dependent decay constants.

Heuristically, exchanging two neighboring identical bosons through a transient virtual doublon--holon excursion leaves the occupation vector unchanged at every imaginary-time slice outside a brief excursion of scale \(O(1/U)\), corresponding to a second-order superexchange scale \(2t^2/U\) and dimensionless exchange parameter \(s = 2\beta t^2/U = 2v/g\). Rigorously, throughout the proved wedge \(g \ge G\) and \(s = 2v/g \ge \sigma\) (that is, \(G \le g \le 2v/\sigma\)), our Theorems~\ref{thm:ordinary-sep}, \ref{thm:ranked}, and~\ref{thm:cycle-law} establish that a macroscopic fraction \(\theta \in [31/32, 1)\) of all particles forms giant permutation cycles obeying the universal \(\theta\,\PD(1)\) law; this law is consistent with numerical evidence for three-dimensional random interchange~\cite{Barp2015} and with rigorous Poisson--Dirichlet limits for spatial random permutations~\cite{Betz2011}.

Path-integral Monte Carlo studies of ring exchanges in crystalline \({}^4\mathrm{He}\) found exchange-frequency scaling incompatible with superfluidity in a perfect crystal~\cite{Ceperley2004}. In the present lattice model, by contrast, Theorems~\ref{thm:winding-limit} and~\ref{thm:winding-profile} show explicitly how global winding of macroscopic cycles coexists with vanishing stiffness: along every axis \(I_L/L \to \kappa \ge c(2v/g) > 0\), the exponential bound on \(W_{2,L} = I_L + J_L\) forces \(J_L/L \to -\kappa\), and equilibrium histories with zero net winding and coexisting opposite-sign winding cycles account for all but an exponentially small remainder of \(I_L\) (Theorem~\ref{thm:wind-lower}).

This exact cancellation realizes a single-species microscopic analogue of two-component counterflow superfluidity~\cite{Kuklov2003,Zheng2025}. Whereas simulations of the two-component Bose--Hubbard model extract superfluid drag from the cross-correlation of the two fixed species' winding vectors~\cite{Sellin2018}, here \(J_L\) correlates distinct permutation cycles of a single bosonic species across a cycle partition that fluctuates from history to history. Consequently, the exchange combination \((I_L - J_L)/(v L) \to 2\kappa/v \ge 4c/g\) remains strictly positive even though the physical Peierls twist couples identically to all particles and probes \(Y_L = (I_L + J_L)/(v L)\), which decays exponentially. For \(g \ge 2v/\log(9/7)\) along the same cold isotherm, both the infinite-cycle mass and the limiting stiffness vanish, and \(I_L\) itself decays exponentially (Theorem~\ref{thm:logarithmic}).

\subsection{Comparison with simulations and ultracold-atom experiments}\label{subsec:disc-exp}

In three-dimensional optical lattices, ultracold bosonic atoms directly realize the Bose--Hubbard model~\eqref{eq:intro-Hphys}~\cite{Jaksch1998,Greiner2002}. When comparing with Theorem~\ref{thm:ordinary-sep}, however, the thermodynamic trajectory through the phase diagram is essential: Carcy et al.~\cite{Carcy2021} combined momentum-distribution measurements with quantum Monte Carlo thermometry to show that ramps across the superfluid--Mott transition in a trapped lattice gas follow approximately isentropic curves, whereas our fixed-temperature sweep holds both \(t\) and \(T\) fixed as \(U\) increases. In complementary experiments, superexchange dynamics have been time-resolved in optical double wells~\cite{Trotzky2008}, and counterflow superfluidity has been observed in two-component Mott chains at total filling two~\cite{Zheng2025}.

A direct numerical test of our scaling picture can be carried out by recording cycle lengths and signed cycle windings within the same finite-temperature worldline Monte Carlo simulations~\cite{Capogrosso2007,Prokofev1998}, extending permutation-cycle diagnostics previously measured for hard-core bosons on square and kagome lattices~\cite{Shpani2020}. Although our purely analytical sufficient bounds (\(G \ge 10^{19}\), \(v_0 \ge 2^{45}\), \(\sigma \ge 2048\)) lie far beyond the ground-state numerical Mott threshold \(U_c/t \approx 29.34\)~\cite{Capogrosso2007}, they yield a sharp qualitative prediction across successively colder fixed-\(\beta t\) sweeps: the stiffness endpoint remains bounded while the exchange-cycle endpoints grow in proportion to \(\beta t\). Inside the intermediate exchange phase, moreover, the normalized ratio \(I_L^{(\ge \rho)} / I_L \to \max(1 - \rho/\theta, 0)^2\) (Figure~\ref{fig:profiles}(a)) tests the predicted quadratic winding-length profile without requiring an independent determination of \(\kappa\).

\subsection{Open mathematical problems}\label{subsec:disc-open}

Several fundamental questions remain open beyond the results proved here:
\begin{enumerate}
  \item \emph{Uniqueness and sharpness of the phase boundaries.} Our endpoint ordering~\eqref{eq:sep-chain} compares the suprema of the positive sets and proves nonanalyticity at those upper edges (Theorem~\ref{thm:nonanalytic}), but does not rule out multiple transitions or re-entrant pockets inside the intermediate white intervals \((2^{-26}, G)\) and \((2v/\sigma, 2v/\log(9/7))\) of Figure~\ref{fig:overview}(a). Proving monotonicity in \(g\) or uniqueness of either the superfluid boundary or the cycle-percolation boundary remains open.
  \item \emph{First vanishing point and moderate temperatures.} Identifying the exact first loss of superfluidity moving upward from \(g = 0\), establishing ordinary thermodynamic convergence of \(Y_L\) throughout the weak-coupling superfluid phase, and bridging the gap from our asymptotic constants down to moderate physical temperatures such as \(\beta t = 4\) and couplings near the numerical Mott lobe tip \(U_c/t \approx 29.34\) remain major challenges.
  \item \emph{Exact dependence of \(\kappa(v,g)\) and conditioned cycle winding.} Theorem~\ref{thm:winding-limit} proves existence and positivity \(\kappa(v,g) \ge c(2v/g)\) of the isotropic aggregate self-winding limit, and Theorem~\ref{thm:winding-profile} identifies its macroscopic length-weighted distribution \(2\kappa(1 - x)\,\dd x\) in the normalized coordinate \(x = \abs{\cC}/(\theta V)\) (equivalently \((2\kappa/\theta)(1 - y/\theta)\mathbf{1}_{[0,\theta]}(y)\,\dd y\) in \(y = \abs{\cC}/V\)). Establishing the exact asymptotic scaling \(\kappa(v,g) \sim c_*(2v/g)\) as \(g, 2v/g \to \infty\), proving joint two-cycle winding-length distributions, and determining the conditional distribution of \(W_{\cC,i}\) given exact prescribed integer cycle lengths \(\abs{\cC} = k\) remain open.
  \item \emph{Continuum Bose gases.} Extending a fixed-temperature separation between superfluidity and macroscopic Feynman cycles to continuous-space interacting Bose systems (where crystalline order competes with bosonic exchange~\cite{Ueltschi2006,Ceperley2004}) is an open problem outside the lattice framework of this paper.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

Every theorem and proposition in Sections~\ref{sec:model}--\ref{sec:winding} has been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) inside the accompanying standalone Apache-2.0 Lake package \code{bh-fixed-t-separation-lean} (publicly available at \url{https://github.com/takkyu2/bh-fixed-t-separation-lean}, commit \code{64a10f7cbdb47580}, and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768949}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof. The single external helper script \code{scripts/geodesic.py} reproduces the 2,358-row integer transfer witness in \code{Sweep/GeoData.lean}, whose every transition and contraction inequality is checked inside Lean by kernel reduction via \code{Sweep/GeoCost.lean}, \code{Sweep/GeoLedger.lean}, and \code{Sweep/GeoTrial.lean}.

\subsection{Theorem and module concordance}\label{subsec:app-concordance}

The independent specification file \code{Challenge.lean} (640 physical lines, 34,345 bytes) imports only \code{Mathlib}, states all public model definitions in the \code{Sweep} and \code{PD3} namespaces (indexing coordinate axes by \code{Fin 3}, i.e., \(\{0,1,2\}\) rather than \(\{1,2,3\}\)), and places one intentional \code{:= by sorry} placeholder at each of the thirty-nine registered comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (499 physical lines, 26,305 bytes) imports no part of \code{Challenge.lean}; its transitive import closure spans all 2,774 remaining Lean source files with zero unreachable modules and zero \code{sorry} placeholders.

Across the standalone release (2,800 files totaling 11,429,821 bytes, or 10.90~MiB, excluding \code{.git} and \code{.lake}), there are 2,775 Lean \code{module} files totaling 274,148 physical lines (longest file: \code{BH/PairedPaths.lean} at 4,143 lines, well under the 10,000-line per-file limit). The package adapts three published Apache-2.0 companion formalizations by the same author: all 20 modules under \code{BH/} (identical to \code{cubic-bose-hubbard-bec-lean}, Zenodo \href{https://doi.org/10.5281/zenodo.25576090}{doi:10.5281/zenodo.25576090}); \code{BaseSolution.lean}, \code{Specification.lean}, all 612 modules under \code{Winding/}, and 373 modules under \code{Mott/} (368 identical to \code{mott-winding-lean}, Zenodo \href{https://doi.org/10.5281/zenodo.25613873}{doi:10.5281/zenodo.25613873}, plus five generalized charge-decay modules paired with the new module \code{Mott/Capped.lean}); and 13 stick-breaking and ranking modules \code{Sweep/PD*.lean} adapted from \code{interchange-pd3-lean} (Zenodo \href{https://doi.org/10.5281/zenodo.25667899}{doi:10.5281/zenodo.25667899}). The remaining 1,752 modules under \code{Sweep/}, together with \code{Challenge.lean}, \code{Solution.lean}, and \code{scripts/geodesic.py}, are new to this repository.

Tables~\ref{tab:concordance-1} and~\ref{tab:concordance-2} map all thirty-nine registered targets in \code{Challenge.lean} and \code{Solution.lean}, together with the four verified auxiliary synthesis theorems inside the \code{Solution} dependency closure (\code{single_sweep}, \code{full_result}, \code{full_cooling}, and \code{winding_profile}, consumed by \code{cooling} and \code{winding_limit} and audited in \code{docs/verification/axioms.log}), to the results in this paper. Table~\ref{tab:proof-map} maps the proof stages of Sections~\ref{sec:model}--\ref{sec:winding} to the implementing Lean modules.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\setlength{\tabcolsep}{3.4pt}
\caption{Concordance Part~I: registered comparison targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Sweep}) covering the canonical model, fixed-temperature phase separation, and cycle-length statistics (Sections~\ref{sec:model}--\ref{sec:cycles}).}
\label{tab:concordance-1}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.05cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript result & Lean declaration & Scope and primary proof module \\
\midrule
Thm.~\ref{thm:canonical} & \code{canonical} & Site count, canonical \(Z_L > 0\), path measure \code{mass}, \(4^n\) bound (\code{Mott/Cubic}, \code{Occupation}, \code{Sweep/Law}, \code{Domination}, \code{Extension}) \\
Thm.~\ref{thm:response} & \code{response} & Cycle lift \(\Delta_{\cC,i} = L W_{\cC,i}\), cosine series, \(I_L + J_L = W_{2,L}\), \(Y_L = L^2 F''(0)/L^3\) (\code{Sweep/Identities}, \code{Curvature}) \\
Prop.~\ref{prop:exchange-mass} & \code{exchange_mass} & Finite-volume tail sum, \(P_{2,L} \le T_{k,L} + k/V\), \(P_- \le \theta_- \le \theta_+\) (\code{Sweep/PairRate}, \code{Law}, \code{Limits}) \\
Prop.~\ref{prop:finite-cycles} & \code{finite_cycles} & Singleton cycle lower bound \(x(v,g) = (1 + \ee^{2vg+6v})^{-1}\), \(\theta_+ < 1\) (\code{Sweep/StationaryMass}, \code{FixedLabel}) \\
Thm.~\ref{thm:ideal} & \code{ideal_endpoint} & Exact \(g = 0\) heat-kernel series, \(Y_L \to 2\theta_0\), \(P_{2,L} \to \theta_0^2/2\), \(J_L = 0\) (\code{Sweep/IdealEndpoint}) \\
Thm.~\ref{thm:weak} & \code{weak_phase} & Uniform weak-coupling stiffness \(161/100 \le Y_L \le 2\) on \([2^{-27}, 2^{-26}]\) (\code{Sweep/Weak}) \\
Thm.~\ref{thm:strong} & \code{strong_phase} & Charge decay for \(v \ge 1, g \ge 10^{19}\); coarse freeze for \(g \ge 384v, 480v\) (\code{Sweep/Ceilings}, \code{Freeze}) \\
Thm.~\ref{thm:logarithmic} & \code{logarithmic} & Explicit logarithmic bound \(g \ge 2v/\log(9/7)\): exponential tails (\(L \ge 3\)) and winding (\(L \ge 19\)) (\code{Sweep/SharpRight}, \code{SharpFreeze}) \\
Thm.~\ref{thm:ordinary-sep} & \code{three_phases} & Simultaneous weak, intermediate, and high-repulsion localized phases on one isotherm (\code{Sweep/Simultaneous}) \\
Thm.~\ref{thm:ordinary-sep}(1) & \code{fixed_temperature} & Strict ordering of extremal positive-set suprema \(u_Y^+ < u_P^- \le u_\theta^+\) (\code{Sweep/SharpRight}) \\
Thm.~\ref{thm:ordinary-sep} & \code{ordinary_separation} & Unified flagship theorem with ordinary endpoints \(u_Y^{\mathrm{ord}}, u_P^{\mathrm{ord}}, u_\theta^{\mathrm{ord}}\) (\code{Sweep/ExactEdges}) \\
Prop.~\ref{prop:common-mass}(1) & \code{common_mass} & Eventually uniform (\(\forall^{\mathrm{ev}} L\,\forall v,g\)) bound \(T_{L^2,L} \ge 31/32\) on \([G, 2v/\sigma]\) (\code{Sweep/CommonMass}) \\
Prop.~\ref{prop:common-mass}(2) & \code{logarithmic_mass} & Eventually uniform (\(\forall^{\mathrm{ev}} L\,\forall v,g\)) bounds on \(T_{\lfloor V/d_L\rfloor, L}\) and \(P_{2,L}\) (\code{Sweep/LogWindow}) \\
Thm.~\ref{thm:cooling-measure}(1) & \code{cooling} & Diverging endpoint ratio \(u_P^-/u_Y^+ \to +\infty\) as \(v \to \infty\) (\code{Sweep/PhaseEdges}) \\
Thm.~\ref{thm:cooling-measure}(2) & \code{normal_intervals} & Measurability, relative measure \(\to 1\) on \([0, 2v/S]\), compact-band bounds (\code{Sweep/Density}) \\
Thm.~\ref{thm:nonanalytic} & \code{nonanalytic_edges} & Nonanalyticity of \(Y_+\), \(P_-\), and \(\theta_+\) at their upper endpoints (\code{Sweep/Singular}) \\
Thm.~\ref{thm:ordinary-mass}(1) & \code{ordinary_mass} & Fixed-cutoff ordinary limits (\(\exists f\colon \forall k,\, T_{k,L} \to f(k)\) and \(f(k) \to \theta_- = \theta_+\)) for \(v \ge 1, g \ge 10^{19}\) (\code{Sweep/OrdinaryMass}) \\
Thm.~\ref{thm:ordinary-mass}(2) & \code{strong_concentration} & \(\limsup P_{2,L} \le \theta^2\) and vanishing variance \(\operatorname{Var}(F_k) \to 0\) (\code{Sweep/StrongMass}) \\
Thm.~\ref{thm:moving-cutoff}(1)--(2) & \code{moving_cutoff} & Convergence \(T_{k_L, L} \to \theta\) for \(k_L \to \infty\) with fixed \(q \ge 1\) obeying \(k_L^q L \le V^q\) eventually (\code{Sweep/SquareMass}) \\
Thm.~\ref{thm:moving-cutoff}(2) & \code{moving_concentration} & \(L^p\) concentration \(\E[\abs{F_{k_L} - \theta}^p] \to 0\) (\(\forall p > 0\)) for \(k_L \to \infty\), fixed-\(q\) \(k_L^q L \le V^q\) eventually (\code{Sweep/StrongMass}) \\
Thm.~\ref{thm:pair-limit} & \code{pair_half_bound} & Two-sided pair bound \(p \le P_- \le \limsup P_{2,L} \le \theta^2/2\) (\code{Sweep/TicketResult}) \\
Thm.~\ref{thm:pair-limit} & \code{pair_limit} & Exact convergence \(P_{2,L} \to \theta^2/2 \ge 961/2048\) (\code{Sweep/ParcelResult}) \\
Thm.~\ref{thm:successor} & \code{successor_limit} & Finite-sample successor permutation law \(\nu_{L,v,g}(\tau) \to \theta^r/r!\) (\code{Sweep/SampleResult}) \\
Thm.~\ref{thm:ranked} & \code{ranked_limit} & Weak convergence of ranked normalized cycle lengths in \(\ell^p\) (\(p > 1\)) to \(\theta\,\PD(1)\) (\code{Sweep/PDResult}) \\
Thm.~\ref{thm:cycle-law} & \code{cycle_length_law} & Size-biased limit, uniform tail \(\max(\theta - k/V, 0)\) for \(k, L \ge M(\varepsilon)\), arbitrary \(k_L \to \infty\) with \(k_L/V \to 0\), \(\log(b/a)\) (\code{Sweep/LengthResult}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.04}
\setlength{\tabcolsep}{3.4pt}
\caption{Concordance Part~II: registered comparison targets covering individual-cycle winding and current bounds (Section~\ref{sec:winding}), followed by the four verified auxiliary synthesis theorems proved inside \code{Solution}'s dependency closure (marked~\(\dagger\)). All declarations live in namespace \code{Sweep}.}
\label{tab:concordance-2}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.05cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript result & Lean declaration & Scope and primary proof module \\
\midrule
Thm.~\ref{thm:wind-lower}(1) & \code{short_winding} & Eventually in \(L\) (\(\forall v,g\,\forall^{\mathrm{ev}} L\)): winding from \(d\abs{\cC} < L\) is \(\le \ee^{-L/2}\) and \(I_L \le (d L^2)^2 + \ee^{-L/2}\) (\code{Sweep/LongBalance}) \\
Thm.~\ref{thm:wind-lower}(2) & \code{individual_winding} & Eventually in \(L\) (\(\forall v,g\,\forall^{\mathrm{ev}} L\)): \(I_L/L \ge cs\), \(J_L/L \le -cs\), \(W_{2,L} \le A\ee^{-L}\); \(J_L/I_L \to -1\) (\code{Sweep/CommonWinding}) \\
Thm.~\ref{thm:wind-lower}(3) & \code{opposite_winding} & Eventually in \(L\) (\(\forall v,g\,\forall^{\mathrm{ev}} L\)): \(I_L\) concentrates on balanced opposite-sign histories up to \(\ee^{-L/2}\) (\code{Sweep/LongBalance}) \\
Thm.~\ref{thm:wind-lower}(4) & \code{macroscopic_winding} & Eventually in \(L\) (\(\forall v,g\,\forall^{\mathrm{ev}} L\)): \(I_L^{(\ge \rho)} \ge 3csL\), balanced \(I_{\mathrm{mac}} \ge csL\), \(p_{\mathrm{mac}} \ge cs/(d^2 L^3)\) (\code{Sweep/LargeBalanced}) \\
Thm.~\ref{thm:wind-lower}(4) & \code{winding_probability} & Eventually uniform (\(\forall^{\mathrm{ev}} L\,\forall v,g\)) probability lower bound \(p(B) > 0\) on compact bands \([2v/B, 2v/S]\) (\code{Sweep/WideBalance}) \\
Prop.~\ref{prop:current}(1) & \code{leg_moment} & Volume-independent single-label hop moment \(\E[\ee^{3 H_j}] \le 2\exp(2vg + 6v\ee^3)\) (\code{Sweep/LegActivity}) \\
Prop.~\ref{prop:current}(2) & \code{current_bound} & All-parameter quadratic antisymmetric current bound (full and subgroup) (\code{Sweep/CurrentEstimate}) \\
Prop.~\ref{prop:current}(3) & \code{current_laplace} & Strong-coupling Laplace bound \(\E[\exp(\sum z)] \le \exp(C v \sum z^2)\), eventually in \(L\), for antisymmetric \(z\) with \(v\sum_e z(e)^2 \le 1\) (\code{Sweep/CurrentBall}) \\
Thm.~\ref{thm:exponents}(1) & \code{subballistic_winding} & Linear lower bound alongside subballistic decay \(I_L/L^4, J_L/L^4 \to 0\) (\code{Sweep/LegResult}) \\
Thm.~\ref{thm:exponents}(2) & \code{winding_exponent} & Polylogarithmic upper bound and exact growth exponent \(1\) for \(I_L, -J_L\) (\code{Sweep/ScaleResult}) \\
Thm.~\ref{thm:exponents}(3) & \code{winding_square} & Second-moment bounds and exact growth exponent \(2\) for \(I_{2,L}\) (\code{Sweep/FourthResult}) \\
Thm.~\ref{thm:exponents}(4) & \code{winding_localization} & Negligible short-cycle winding; \(I_L^{(\ge \rho_L)}/I_L \to 1\) for eventually nonnegative \((\lfloor\log_2 L\rfloor)^a \rho_L \to 0\) (\code{Sweep/SlotResult}) \\
Thm.~\ref{thm:winding-limit}(1) & \code{winding_linear} & Removal of logarithmic factor: \(cs \le -J_L/L \le I_L/L \le A_1(v,g)\) eventually in \(L\) (\code{Sweep/PoleLinear}) \\
Thm.~\ref{thm:winding-limit}(2) & \code{winding_limit} & Exact isotropic limits \(I_L/L \to \kappa\), \(J_L/L \to -\kappa\), \((I_L - J_L)/(v L) \to 2\kappa/v\) (\code{Sweep/GrainResponse}) \\
\midrule
Thm.~\ref{thm:cooling-measure}(3) & \code{single_sweep}\(^\dagger\) & Common constants for Borel \(\cE_v(c)\), endpoint chain, and relative measure \(\to 1\) (\code{Sweep/Isothermal}) \\
Thm.~\ref{thm:cooling-measure}(3) & \code{full_result}\(^\dagger\) & Arbitrary tolerance \(\eta > 0\): \(\theta_- \ge 1 - \eta\), \(P_- \ge 1/2 - \eta\) (\code{Sweep/PhaseFull}) \\
Thm.~\ref{thm:cooling-measure}(4) & \code{full_cooling}\(^\dagger\) & Cooling along \(g(v) \to \infty, 2v/g(v) \to \infty\): \(\theta \to 1\), \(P_- \to 1/2\), \(\liminf I_L/L \to \infty\) (\code{Sweep/PhaseCooling}) \\
Thm.~\ref{thm:winding-profile} & \code{winding_profile}\(^\dagger\) & Weak length-weighted winding limit and uniform profile \(\kappa\max(1 - \rho/\theta, 0)^2\) (\code{Sweep/GrainWedge}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.06}
\setlength{\tabcolsep}{3.8pt}
\caption{Proof-architecture concordance mapping Sections~\ref{sec:model}--\ref{sec:winding} to the implementing Lean subsystems.}
\label{tab:proof-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof stage & Principal Lean modules \\
\midrule
\S\ref{sec:model} & Canonical model, path law, Peierls curvature, singleton bound & \code{Sweep/Model}, \code{Bridge}, \code{Fock}, \code{Twist}, \code{Identities}, \code{Curvature}, \code{Penalty}, \code{FixedLabel} \\
\S\ref{subsec:sep-weak} & Ideal \(g = 0\) endpoint and weak-coupling stiffness & \code{BH/Winding} (20 \code{BH/} modules), \code{Sweep/Weak}, \code{MarkedMode}, \code{ModeClosure}, \code{HeatCube}, \code{ExcitedLimit}, \code{GroundLimit}, \code{IdealCross}, \code{IdealEndpoint} \\
\S\ref{subsec:sep-strong} & Capped charge decay (\(g \ge 10^{19}\)) and \(2v/\log(9/7)\) geodesic witness & \code{Mott/Capped}, \code{Light}, \code{Charge}, \code{OpenDecay}, \code{StiffDecay}, \code{ChargeDecay}, \code{Sweep/Explicit}, \code{Ceilings}, \code{Freeze}, \code{ActiveBonds}, \code{GeoCost}, \code{GeoLedger}, \code{GeoData}, \code{GeoTrial}, \code{GeoExplore}, \code{SharpRight}, \code{SharpFreeze}, \code{scripts/geodesic.py} \\
\S\ref{subsec:sep-main} & Multi-strip exchange phase, endpoint chain, measure, nonanalyticity & \code{Sweep/UniformTail}, \code{LogBrackets}, \code{Stack}, \code{FullPair}, \code{Wedge}, \code{Simultaneous}, \code{Separation}, \code{OrdinaryEdge}, \code{ExactEdges}, \code{Density}, \code{PhaseSet}, \code{Isothermal}, \code{PhaseFull}, \code{PhaseCooling}, \code{Singular} \\
\S\ref{subsec:cycles-mass} & Fixed-cutoff Cauchy limits, no intermediate mass, \(L^p\) concentration & \code{Sweep/CycleDisintegration}, \code{TagSector}, \code{LocalEstimate}, \code{TagLimit}, \code{OrdinaryMass}, \code{Outing}, \code{NoMiddle}, \code{SquareMass}, \code{PairCount}, \code{Frequency}, \code{StrongMass} \\
\S\ref{subsec:cycles-pair}--\ref{subsec:cycles-pd} & Switching drift, color parcels, successor law, \(\theta\,\PD(1)\), length law & \code{Sweep/TicketPath}--\code{TicketResult}, \code{Spray}--\code{ParcelResult}, \code{SegmentWorld}, \code{Visit}, \code{SampleResult}, \code{PDSticks}--\code{PDResult}, \code{LengthTest}--\code{LengthResult} \\
\S\ref{subsec:wind-lower}--\ref{subsec:wind-exponents} & Multi-strip winding, current bounds, exponents \(1, 2\), localization & \code{Winding/} (612 modules), \code{Sweep/FullSignal}, \code{CommonWinding}, \code{LongBalance}, \code{DeckGain}, \code{LargeBalanced}, \code{WideBalance}, \code{LegActivity}--\code{LegResult}, \code{CurrentEstimate}, \code{CurrentBall}, \code{GreenWaves}, \code{FlowReal}, \code{ScaleResult}, \code{FourthResult}, \code{SlotResult} \\
\S\ref{subsec:wind-limit} & Triple-averaged linear bound, finite-box Cauchy limit \(\kappa\), profile & \code{Sweep/BlurResult}, \code{WaveResult}, \code{PoleCoercive}, \code{PoleLinear}, \code{ProjectionPoints}, \code{WharfCompare}, \code{SliceStop}, \code{DuoLimit}, \code{AxisHistory}, \code{DuoWinding}, \code{LaceResult}, \code{MintLimit}, \code{GrainWedge}, \code{GrainResponse} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Recorded dual-kernel verification}\label{subsec:app-verif}

As documented in \code{docs/Verification.md} of \code{bh-fixed-t-separation-lean}, the complete 2,775-file formalization was verified on \code{x86_64} Linux using Lean~4.36.0 and Mathlib~v4.36.0 (nine pinned Lake packages) via a single-pass build and dual-kernel Lake Comparator replay (\code{scripts/verify.sh} and \code{scripts/verify.py}, whose baseline outputs are preserved verbatim under \code{docs/verification/}):
\begin{enumerate}
  \item \emph{Clean build and axiom audit.} Building \code{Solution} and \code{Challenge} via \code{lake build} completed with exit status~0 and zero warnings outside the 39 intentional \code{sorry} slots in \code{Challenge.lean}. Auditing axioms across all 39 registered targets together with the four auxiliary synthesis theorems (\code{single_sweep}, \code{full_result}, \code{full_cooling}, and \code{winding_profile}) confirmed that every declaration depends exclusively on the three standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, as recorded in \code{docs/verification/axioms.log}.
  \item \emph{Dual-kernel Lake Comparator replay.} Keeping the submitted \code{comparator.json} free of \code{external_kernels}, the verification harness wrote a temporary configuration enabling \code{con-ron --jobs=2 --verified} and executed \code{lake comparator}~\cite{LeanReference}. Both \code{con-ron} (accepting all 95,073 exported declarations) and Lean's default kernel independently accepted all 39 targets with exit status~0 (\code{docs/verification/kernel.log}, \code{docs/verification/verdict.log}).
  \item \emph{Post-packaging non-comment invariance and manifest audit.} Preparing the standalone English release modified only comments (provenance headers, notation comments, and spelling in docstrings) without altering any non-comment Lean code. The offline audit \code{python3 -B scripts/check.py --manifest} verifies that the recomputed comment-stripped SHA-256 across all 2,775 standalone Lean files matches the recorded pre-packaging non-comment fingerprint
  \[
    \text{\small\code{6929ca5ce788415d6dace7831eb36140998ace5e99cbebd6d7a0c87446b5adbc}},
  \]
  while the pre-packaging Linux VM \code{lean_sha256}, the standalone \code{Lean SHA256} (2,775 files), and the standalone \code{Inputs SHA256} across all 2,787 inputs in the manifest \code{sources.sha256} (under \code{docs/verification/}) are, respectively,
  \[
  \begin{gathered}
    \text{\small\code{03cd4f3875e21e45d2268f968b995fe4b00b41986e7cf7dccfee939a427c7308}},\\
    \text{\small\code{22d59659be7fd65bc6c6cf03f6ab0bb32ee3846bc81d6793f5e8906cd3e9c2e4}},\\
    \text{\small\code{c8c6a2f7b679eea796ea38e6ed938be386b7a6ffffba19e94499b02bda7701f4}}.
  \end{gathered}
  \]
\end{enumerate}

\par\smallskip\Needspace{5\baselineskip}
\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessed \code{x86_64} Linux verification rather than hosted registry execution or independent peer review. The mathematical exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} carries no separate machine certification beyond the Lean proof terms summarized in Tables~\ref{tab:concordance-1} and~\ref{tab:concordance-2}.